\documentclass[11pt]{article}

\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsfonts,amsthm}
\usepackage{algorithmic}
\usepackage{algorithm}
\usepackage{float}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array}
\usepackage{multirow}
\usepackage{bm}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\usepackage{url}
\usepackage{microtype}
\usepackage[authoryear,round]{natbib}
\bibpunct{(}{)}{;}{a}{}{,}
\makeatletter
\newcommand{\fnm}[1]{#1}
\newcommand{\sur}[1]{#1}
\newcommand{\orgdiv}[1]{#1}
\newcommand{\orgname}[1]{#1}
\newcommand{\orgaddress}[1]{#1}
\newcommand{\city}[1]{#1}
\newcommand{\postcode}[1]{#1}
\newcommand{\state}[1]{#1}
\newcommand{\country}[1]{#1}
\def\@authortext{}\def\@affiltext{}\def\@emailtext{}
\def\@keywordstext{}\def\@abstracttext{}
\renewcommand{\title}[2][]{\def\@title{#2}}
\renewcommand{\author}[2][]{\def\@authortext{#2}}
\newcommand{\affil}[2][]{\def\@affiltext{#2}}
\newcommand{\email}[1]{\def\@emailtext{#1}}
\newcommand{\keywords}[1]{\def\@keywordstext{#1}}
\renewcommand{\abstract}[1]{\def\@abstracttext{#1}}
\renewcommand{\maketitle}{%
  \thispagestyle{plain}%
  \begin{center}
    {\LARGE\bfseries\@title\par}\vspace{1.4em}%
    {\large\@authortext\par}\vspace{0.7em}%
    {\small\@affiltext\par}\vspace{0.4em}%
    {\small\texttt{\@emailtext}\par}%
  \end{center}
  \vspace{1.2em}%
  {\small\noindent\textbf{Abstract}\par\vspace{0.3em}
   \noindent\@abstracttext\par\vspace{0.9em}
   \noindent\textbf{Keywords}\quad\@keywordstext\par}
  \vspace{1.6em}}
\makeatother
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcounter{subsubsubsection}[subsubsection]

\begin{document}

\title[Ball-ArgMin for Corridor Landscapes]{Ball-ArgMin: A Variable
Neighbourhood Descent Rule for Corridor Landscapes with Repeated Escape}

\author[1]{\fnm{Nikhil} \sur{Acharya}}
\email{25bma025@nith.ac.in}

\affil[1]{\orgdiv{Department of Mathematics and Computing},
\orgname{National Institute of Technology Hamirpur},
\orgaddress{\city{Hamirpur}, \postcode{177005},
\state{Himachal Pradesh}, \country{India}}}

\abstract{Graph search moves between connected states to find a target. Because evaluating a state can be expensive, the aim is to reach the target with as few evaluations as possible. Greedy descent stops at a deceptive minimum; variable neighbourhood descent escapes by searching farther from the current state. Prior work has studied neighbourhood shape and width growth separately, and not their interaction when the search must escape repeatedly.

We introduce Ball-ArgMin for this setting. It searches a geodesic ball, grows its width multiplicatively, penalises recent revisits and dead ends, and predicts when to widen rather than waiting for a stall. Its effect is largest when objective values are noisy. Across five corridor instances and three noise levels, it outperforms textbook shell descent in all fifteen settings, by 14 to 24 percentage points at comparable evaluation cost. In deterministic settings, predictive widening further reduces the evaluation cost by 7–9\%.
}


\maketitle

\section{Introduction}
\label{sec:intro}
Many search problems can be represented by a graph whose vertices are states and whose
edges connect states that can be reached in one move. Each state has an objective
value. The goal is to find a good state without evaluating every vertex, since each
evaluation may be costly.
 
Let $G=(\mathcal{V},\mathcal{E})$ be a graph with vertex set $\mathcal{V}$ and edge
set $\mathcal{E}$. Each vertex $v$ has a non-negative objective value $f(v)$. From a
given start vertex, the task is to find a vertex with $f(v)\le\epsilon$ while making
as few evaluations of $f$ as possible. The threshold $\epsilon$ defines success. We
measure cost by objective evaluations rather than running time, as is standard for
local search on vertex-valued graphs \citep{llewellyn1989local} and graph-based
nearest-neighbour retrieval \citep{malkov2018efficient}.
 
Greedy descent moves to the best neighbour whenever that neighbour has a lower
objective value. It succeeds if every vertex above the threshold has a neighbour
with a strictly lower value. It stops at a deceptive minimum: a non-target vertex
whose neighbours all have higher values.
 
Variable neighbourhood descent addresses this failure
\citep{mladenovic1997vns,hansen2003vns}. It searches a neighbourhood of width $w$
around the current vertex $x$, rather than checking only immediate neighbours. When
the search stalls, it increases the width; after progress, it resets the width to
its minimum. A wider search can get past a deceptive minimum, while resetting limits
cost during successful descent.
 
On a graph, variable neighbourhood descent involves two linked choices. The first is
neighbourhood shape. The original formulation uses nested neighbourhoods
$N_1\subset N_2\subset\cdots$. On a graph, these can be geodesic balls $B(x,w)$,
which contain all vertices within $w$ hops of $x$. A cheaper alternative is to
evaluate only the shell $S(x,w)$, containing vertices exactly $w$ hops away
\citep{diana2020vnd,lu2011neighborhood}. The second choice is how to update the
width: textbook pseudocode increments an integer width by one, while trust-region
and pattern-search methods often scale a real-valued quantity multiplicatively
\citep{torczon1997pattern,audet2006mads}. Prior work has mostly studied these choices
separately, with greater attention to neighbourhood shape
\citep{duarte2018vnd,denbesten2001}.
 
We study corridors with repeated escape: deceptive minima arranged in a chain, where
the search must move uphill for several steps to escape each minimum before it can
descend again. Long-path problems have this structure \citep{horn1994long}. It also
arises whenever progress routinely requires backing out of a dead end, so that
escape costs dominate the total search cost.
 
We present Ball-ArgMin, designed to reduce the cost of repeated escapes. It searches
geodesic balls, updates width multiplicatively, minimises a composite potential
rather than the objective alone, and predicts when to widen.

Our contributions in this work are as follows.
\begin{enumerate}
    \item We introduce Ball-ArgMin, a variable neighbourhood descent
    rule for corridor landscapes with repeated escape, combining
    geodesic-ball neighbourhoods, multiplicative width updates, a
    composite potential, and predictive widening
    (Section~\ref{sec:methods}).

    \item We measure reliability and cost under noisy objective evaluations against
    seven alternatives, including two baselines that allocate reads by statistical
    separation, and derive the relationship between repeated reads and estimation
    variance (Sections~\ref{sec:noisy} and~\ref{sec:noisyresults}).

    \item We cross the two design choices and attribute their effects separately: the
    ball geometry carries the reliability gain under noise, and predictive widening
    carries the deterministic cost saving (Section~\ref{sec:attribution} and
    Appendix~\ref{sec:ablation}).

    \item We derive exact cost identities for repeated neighbourhood
    evaluations during an escape, and an identity relating total cost
    to route length and cost per hop (Sections~\ref{sec:ascent} and \ref{sec:route}).

    \item We compare Ball-ArgMin with standard methods on seven synthetic graph
    families and a held-out corridor generator, and identify the conditions under
    which it is cheaper (Sections~\ref{sec:results}--\ref{sec:oos}
    and~\ref{sec:answer}).
\end{enumerate}

Table~\ref{tab:symbols} lists the symbols used throughout.

\begin{table}[!t]\centering
\caption{Symbols used in the paper.}
\label{tab:symbols}\small
\begin{tabular}{@{}l >{\raggedright\arraybackslash}p{0.30\textwidth} @{\hspace{1.5em}} l >{\raggedright\arraybackslash}p{0.30\textwidth}@{}}
\toprule
Symbol & Meaning & Symbol & Meaning \\ \midrule
$G=(\mathcal{V},\mathcal{E})$ & graph & $\alpha$, $\lambda$, $\mu$ & recency strength, recency decay, dead-end strength \\
$f$ & objective value at a vertex & $\Delta\!f_m$ & range of $f$ over $V_m$ \\
$\epsilon$ & target threshold & $\rho_m$, $\theta$ & horizon statistic and its threshold \\
$d(u,v)$ & shortest-path distance & $j$ & number of rank gaps in the horizon average \\
$B(x,w)$, $S(x,w)$ & geodesic ball and shell of width $w$ & $r$, $s_i(x)$ & escape distance; vertices exactly $i$ hops from $x$ \\
$x_m$, $V_m$ & current vertex and neighbourhood at iteration $m$ & $\Phi$ & reset penalty of a ball ascent \\
$w_m$ & width at iteration $m$ & $C$, $H$ & total objective calls and route length in hops \\
$\mathcal{S}_{\mathrm{int}}$, $\mathcal{S}_{\mathrm{cont}}$ & integer and continuous width schedules & $\omega$, $\iota$ & cost-per-hop ratio and route-length ratio of two rules \\
$\sigma_m$, $t_m$ & dispersion and stall count of $\mathcal{S}_{\mathrm{cont}}$ & $k$ & number of cells in a chain \\
$\beta$ & shrink factor of $\sigma$ after progress & $\eta$, $n(v)$ & noise level; number of reads of vertex $v$ \\
$q_m$ & composite potential & $w_{\max}$, $j_{\max}$ & width cap and horizon rank cap \\
$h$, $L$ & barrier height; spur length or lattice side & $\delta$ & mean degree of a random near-regular graph \\
\bottomrule
\end{tabular}
\end{table}

\section{Related Work}
\label{sec:related}
Local search performance depends on how candidate moves are defined and how much of the
search space each step explores. Larger neighbourhoods can escape local minima, but they
cost more to evaluate. Very large-scale neighbourhood search addresses this trade-off
when neighbourhoods are too large to enumerate \citep{ahuja2002vlsn}. \citet{horn1994long} illustrate it with the long-path problem: a small search radius
gets stuck in the corridor, while a large jump can skip ahead. These works motivate the
width choice in variable neighbourhood descent, but do not study how to update the width
between steps.

The best neighbourhood also depends on the landscape. \citet{rajabi2023stagnation} study a stagnation-aware search that flips exactly $k$ bits
and identify instances where ordinary bit mutation performs better. \citet{ochoa2018perturbation} relate operator performance to global landscape structure
through local optima networks. Together, these studies show that no neighbourhood shape
works best on every problem.

Variable neighbourhood descent (VND) studies the width question directly, but prior
work usually varies one design choice at a time. \citet{duarte2018vnd}
list the update rule alongside the choice and ordering of neighbourhoods. \citet{diana2020vnd}, \citet{lu2011neighborhood}, and \citet{denbesten2001} compare neighbourhood types or traversal
orders. \citet{battiti1994reactive} and \citet{hoos2002adaptive} instead adapt search parameters during a run. These studies do
not test how neighbourhood shape and width updates interact, because one choice remains
fixed while the other changes.

Recent studies also focus on one part of the search. \citet{robles2025shake} compare five shake strategies within a fixed descent scheme.
\citet{davidovic2025parallel} survey parallel variants without changing the width update.
\citet{mussabayev2025vls} change the landscape rather than the
neighbourhood. ADNS \citep{adns2025} adapts neighbourhood size from observed behaviour
but fixes its shape. \citet{wallace2024minimal} gives conditions under which
neighbourhood search beats blind search, using objective differences but no distance
measure and assuming a deterministic objective. These studies do not examine the joint
effects of neighbourhood shape, width updates, and noisy evaluations.

Counting objective evaluations is also common in graph-based nearest-neighbour search.
\citet{malkov2018efficient} use greedy descent on a hierarchical
navigable small-world graph and count distance evaluations. \citet{wang2021annsurvey} compare graph-based methods on a shared benchmark. \citet{khanna2025sparse} study how sparse a graph can be while
greedy descent still finds the true nearest neighbour. Geographic routing faces a
similar local-minimum problem: \citet{karp2000gpsr} route packets to the
neighbour closest to the destination and add a recovery rule for local minima. \citet{leong2006geographic} later removed that rule's planarity
requirement.

Algorithm ablations ask a related but different question. \citet{fawcett2016ablation} change one setting at a time between two configurations and
measure each step's effect. This approach does not reveal interactions between settings.
\citet{hutter2014fanova} estimate such interactions by
decomposing performance variance into main and interaction effects with functional
ANOVA. Their method identifies which parameters explain variation across a
configuration space, but not the effect of one named choice at each level of another
for a specific instance family.

Recent surveys cover the broader VNS literature \citep{brimberg2023vns,dearmas2025survey}.
The closest approach to our question is topological VNS by \citet{filipovic2024tvns}, which adds a parameter for neighbourhood shape as well as size.
They compare shapes across problem classes but do not test them against different width
schedules.

In summary, prior work has studied neighbourhood shape and width adaptation separately.
To our knowledge, their interaction has not been tested for graph-based variable
neighbourhood descent.

\section{Methodology}
\label{sec:method}
\subsection{Problem Setting}
\label{sec:setting}
We use a finite, simple, undirected graph $G=(\mathcal{V},\mathcal{E})$ and an
objective $f:\mathcal{V}\to\mathbb{R}_{\ge0}$. Let $d(u,v)$ be the number of edges
in a shortest path between $u$ and $v$, or $\infty$ if no such path exists. For a
vertex $x$ and width $w$, define its geodesic ball and shell as follows:
\[
\begin{aligned}
B(x,w)&=\{v\in\mathcal{V}: d(x,v)\le w\},\\
S(x,w)&=\{v\in\mathcal{V}: d(x,v)=w\}.
\end{aligned}
\]
Starting from a source $x_0$, the task is to find a vertex $v$ with $f(v)\le\epsilon$. In
every instance used here the target is the unique vertex at or below $\epsilon$, and
$\epsilon=10^{-3}$.
 
We measure cost by the number of evaluations of $f$. A shared counting evaluator
charges one call for every inspected vertex, including repeat inspections. We do not
charge for breadth-first search over the graph, constructing a neighbourhood (which
takes $\Theta(\mathrm{vol}_G(B(x,w)))$ adjacency operations), or sorting for the
horizon rule. This model is appropriate when evaluating $f$ is the main cost, as in
prior work on graph search and nearest-neighbour retrieval
\citep{llewellyn1989local,malkov2018efficient}.
 
\subsection{Datasets}
\label{sec:data}
We test the rule on synthetic graph families. Their generators are deterministic for a
given seed and plant deceptive minima by design, allowing us to vary the structure under
study. The cost identities apply when the search must escape repeatedly, and the
seven families below vary how often escape is needed and the surrounding landscape
structure. Appendix~\ref{app:gen} describes the generators.
 
\subsubsection{Trap Chains}
\label{fam:trap}
We use regular and randomised variants. Each graph is a line of $k$ cells, with one
trap per cell. A cell contains an entry, a three-vertex pocket that slopes away from
the target, and a backbone vertex behind a barrier of height $h=25$. We call $h$ the
gate height. The cost is unchanged when $h$ varies from 5 to 400
(Section~\ref{sec:results}). Greedy descent stops in the first pocket; the escape
distance is four in every cell (Figure~\ref{fig:trap}; Appendix~\ref{app:gen}). In
the randomised variant, each cell gets an independently drawn depth, pocket offsets,
and barrier height.

\begin{figure}[!htbp]\centering
\begin{tikzpicture}[scale=0.95,
  v/.style={circle,draw,inner sep=0pt,minimum size=5pt,fill=white},
  e/.style={draw,black!60,line width=0.5pt},
  esc/.style={draw,black,line width=1.3pt,-latex}]
  \node[v,label=above:{\small $E_0$\,:\,15}] (E0) at (0,0) {};
  \node[v,label=left:{\small $P^1_0$\,:\,14}] (P1) at (0,-1.05) {};
  \node[v,label=below left:{\small $P^2_0$\,:\,13}] (P2) at (-0.8,-1.95) {};
  \node[v,label=below right:{\small $P^3_0$\,:\,12}] (P3) at (0.8,-1.95) {};
  \node[v,label=above:{\small $G_0$\,:\,40}] (G0) at (2.3,0) {};
  \node[v,label=above:{\small $E_1$\,:\,11}] (E1) at (4.6,0) {};
  \node[v,label=left:{\small $P^1_1$\,:\,10}] (Q1) at (4.6,-1.05) {};
  \node[v] (Q2) at (3.8,-1.95) {};
  \node[v] (Q3) at (5.4,-1.95) {};
  \node (T) at (6.6,0) {\small $\cdots$};
  \foreach \p/\q in {E0/P1,P1/P2,P2/P3,P3/P1,E0/G0,G0/E1,E1/Q1,Q1/Q2,Q2/Q3,Q3/Q1,E1/T}
    \draw[e] (\p) -- (\q);
  \draw[esc] (P3) -- (P1);
  \draw[esc] (P1) -- (E0);
  \draw[esc] (E0) -- (G0);
  \draw[esc] (G0) -- (E1);
\end{tikzpicture}
\caption{Two cells of the regular trap chain at $k=3$, with $f$ beside each vertex.
Greedy descent enters the pocket and stops at $P^3_0$. The arrows mark the shortest
route to a strictly lower vertex, four hops through the gate.}
\label{fig:trap}
\end{figure}

\subsubsection{Spur Chains}
\label{fam:spur}
We use regular and randomised variants. Each graph is a line of $k$ cells, and each
cell contains a spur of length $L$ ending in a terminal pair. Greedy descent follows
the spur and stalls at its far end. The nearest vertex with a lower value is the next
cell's backbone, at distance $r=L+3$ (Appendix~\ref{app:gen}). Unlike the trap
chain, this generator lets us vary the escape distance directly.
 
\subsubsection{Chorded Paths}
\label{fam:chord}
A path carrying four long-range chords and three raised
junctions. This family is not a corridor, because its chords give the current vertex
several geodesic rays toward the target rather than one.
 
\subsubsection{Barrier Paths}
\label{fam:barrier}
A ramp, then a plateau of width $w$ at height $h$, then a
descending tail. One plateau is cleared in a single widening, so escape is not
repeated here.
 
\subsubsection{Lattices}
\label{fam:lattice}
Two- and three-dimensional lattices, with a deceptive vertex near the start
corner. These test neighbourhood growth rather than deception.
 
\subsubsection{Random Near-Regular Graphs}
\label{fam:random}
A random Hamiltonian cycle plus chords to mean
degree $\delta$, with the objective twice the breadth-first distance to the target.
The diameter is logarithmic, as in any random graph of fixed mean degree, and there is no corridor.
 
\subsubsection{Proximity Graphs}
\label{fam:prox}
Uniform points in $\mathbb{R}^2$ or $\mathbb{R}^4$ joined
to their eight nearest neighbours, with the objective ten times the Euclidean
distance to the target, a factor that sets its scale. This is the synthetic counterpart of a retrieval index.
 
In the final two families, we plant deception as either a shallow dip or, when $h>0$,
a pocket behind a barrier of height $h$. We check four conditions on each generated
instance and discard any that fail (Appendix~\ref{app:repro}): greedy descent must
stall; the target must be the unique global minimum; the target must be reachable; and
no above-threshold vertex may have degree one. These checks ensure that the intended
deception is present, success is well defined, the target can be reached, and no
accidental dead end is introduced. We use consecutive seeds listed in
Appendix~\ref{app:gen} until 20 instances pass. The discard rate ranges from 0 to 29\%.
Filtering occurs before any method runs, so all five methods receive the same instances.
 
\subsection{The Ball-ArgMin Rule}
\label{sec:methods}

Ball-ArgMin makes four choices: neighbourhood shape, width growth, move selection, and
when to widen. We describe each choice below and then combine them in the algorithm.

\subsubsection{Neighbourhood Geometry}
\label{sec:geometry}
At iteration $m$, the search is at $x_m$ and uses width $w_m$. Ball-ArgMin reads the
geodesic ball $V_m=B(x_m,w_m)$, which includes every vertex within $w_m$ hops and
contains $x_m$. The alternative is the shell $V_m=S(x_m,w_m)\cup\{x_m\}$, which
reads only the boundary plus the current vertex (Figure~\ref{fig:geom}). Including $x_m$ lets either method
compare candidate values with the current value, and this evaluation is charged. A
shell costs less per step and is the more common choice in the literature
\citep{diana2020vnd,lu2011neighborhood}.

\begin{figure}[!htbp]\centering
\begin{tikzpicture}[scale=0.82,
  v/.style={circle,draw,inner sep=0pt,minimum size=4.6pt,fill=white},
  r/.style={circle,draw,inner sep=0pt,minimum size=4.6pt,fill=black!55},
  e/.style={draw,black!55,line width=0.45pt}]
\foreach \pan/\dx/\lab/\mode in {A/0/{ball $B(x,2)$}/ball, B/6.6/{shell $S(x,2)\cup\{x\}$}/shell}{
  \begin{scope}[xshift=\dx cm]
    \coordinate (x) at (0,0);
    \coordinate (a1) at (-0.95,0.62); \coordinate (a2) at (-0.95,-0.62);
    \coordinate (a3) at (0.95,0.62);  \coordinate (a4) at (0.95,-0.62);
    \coordinate (b1) at (-1.95,1.24); \coordinate (b2) at (-1.95,0);
    \coordinate (b3) at (-1.95,-1.24);\coordinate (b4) at (1.95,1.24);
    \coordinate (b5) at (1.95,0);     \coordinate (b6) at (1.95,-1.24);
    \foreach \p/\q in {x/a1,x/a2,x/a3,x/a4,a1/b1,a1/b2,a2/b2,a2/b3,a3/b4,a3/b5,a4/b5,a4/b6}
      \draw[e] (\p) -- (\q);
    \ifnum\pdfstrcmp{\mode}{ball}=0
      \foreach \n in {x,a1,a2,a3,a4,b1,b2,b3,b4,b5,b6} \node[r] at (\n) {};
    \else
      \foreach \n in {a1,a2,a3,a4} \node[v] at (\n) {};
      \foreach \n in {x,b1,b2,b3,b4,b5,b6} \node[r] at (\n) {};
    \fi
    \node[below=1pt] at (0,-1.55) {\small \lab};
    \node at (0,0.34) {\small $x$};
  \end{scope}}
\end{tikzpicture}
\caption{The two neighbourhood shapes at width $w=2$ around a vertex $x$. Filled
vertices are evaluated. In this graph the ball reads eleven vertices and the shell
seven.}
\label{fig:geom}
\end{figure}

\subsubsection{The Continuous Width Schedule}
\label{sec:scont}
The schedule $\mathcal{S}_{\mathrm{cont}}$ stores width as a real-valued dispersion $\sigma_m$
and counts consecutive stagnant iterations in $t_m$. It has four constants. The dispersion
starts at $\sigma_0=2$ and never falls below the floor $\sigma_{\min}=0.8$. After progress it
shrinks by the factor $\beta$ toward the floor and $t_m$ goes back to zero. After a stall it
grows by the factor $1.4$ and $t_m$ goes up by one. The integer width is then
\[
w_m=\lceil 2.2\sigma_m\rceil+2t_m .
\]
The ceiling converts $\sigma_m$ to an integer. The coefficient $2.2$ gives a starting
width of $\lceil 2.2\sigma_0\rceil=5$ and, once $\sigma$ reaches its floor
$\sigma_{\min}=0.8$, a minimum width of $2$. The term $2t_m$ increases the width by
at least two after each consecutive stall. Starting from the initial settings,
repeated stalls produce widths $5,9,13,19,25,34,46,61$; the integer schedule gives
$1,2,3,4,5,6,7,8$. Multiplicative growth reaches distant escape points in fewer
updates and skips intermediate widths, avoiding repeated evaluations of a ball's
interior. We fix these constants rather than tune them
(Appendix~\ref{app:impl}); Appendix~\ref{sec:tuning} shows how alternatives affect
the results.

\subsubsection{The Integer Width Schedule}
\label{sec:sint}
The schedule $\mathcal{S}_{\mathrm{int}}$ is the textbook update rule: $w$ is an
integer, resets to $w_{\min}=1$ after an improvement, and increases by one after a
stall.

The two schedules are specific width-update rules, not the general ideas of ``discrete'' and
``continuous'' widths. They differ in four ways at once. They start at different widths ($1$
against $5$). They have different smallest widths ($1$ against $2$). They grow by different
steps on a stall ($+1$ against at least $+2$). And they behave differently after progress,
one resetting to $w_{\min}$ and the other shrinking multiplicatively toward a floor. Wherever
this paper reports a ``schedule effect'', it means the ratio
$\mathcal{S}_{\mathrm{int}}/\mathcal{S}_{\mathrm{cont}}$ for these two schedules. Separating
the four differences would take at least sixteen cells.

\subsubsection{The Composite Potential}
\label{sec:potential}
The rule selects moves by minimising a potential $q_m$, not the objective $f$ alone.
At iteration $m$, it reads $f$ on the neighbourhood $V_m$ around its current vertex
$x_m$. Let $\mathbb{T}=\langle x_0,\dots,x_{m-1}\rangle$ record the vertices visited
so far, and let $\Delta\!f_m = \max_{v\in V_m} f(v) - \min_{v\in V_m} f(v)$ be
the objective range in that neighbourhood. The parameters $\alpha$ and $\mu$ control
the penalties for recent visits and dead ends; $\lambda$ controls how quickly the
recency penalty fades. The indicator $\mathbb{1}[\cdot]$ is one when its condition
holds and zero otherwise. For each $v\in V_m$, define
\begin{equation}
\begin{aligned}
q_m(v) ={}& f(v) + \alpha\!\!\sum_{l\,:\,\mathbb{T}_l=v}\!\! e^{-(m-l)/\lambda}\,\mathbb{1}[v\neq x_m]\\
&+ \mu\,\Delta\!f_m\,\mathbb{1}[\deg(v)=1 \wedge f(v)>\epsilon].
\end{aligned}
\label{eq:q}
\end{equation}
The middle term is a recency penalty inspired by Glover's tabu search
\citep{glover1989tabu}. It discourages an immediate return to a recently visited
vertex, with older visits receiving smaller penalties. The last term penalises a
degree-one dead end by one neighbourhood range. Both terms use values already read,
so they require no extra objective evaluations. Appendix~\ref{app:impl} lists the
parameter settings; Appendix~\ref{app:ablate} measures each term's contribution in
all four factorial cells.

\subsubsection{The Horizon Rule}
\label{sec:horizon}
Most rules widen only after a step has failed. The horizon rule widens before that.
It reads the values the iteration has already taken and asks one question: is the
best vertex clearly better than the next one? If the best two are nearly tied, the
step ahead has little to gain, so the rule widens at once.

Sort the potentials on \(V_m\) from low to high. The gap between the best two is
\(q_{(2)}-q_{(1)}\). Compare that gap with the average of the first \(j\) gaps in
the same order. The ratio of the two is \(\rho_m\):
\begin{equation}
\begin{aligned}
\rho_m &=
\frac{q_{(2)}-q_{(1)}}{\displaystyle\frac{q_{(j+1)}-q_{(1)}}{j}}
=\frac{j\bigl(q_{(2)}-q_{(1)}\bigr)}{q_{(j+1)}-q_{(1)}},\\
j&=\min\bigl(|V_m|-1,7\bigr).
\end{aligned}
\label{eq:rho}
\end{equation}
A small \(\rho_m\) means the leader barely leads. When \(\rho_m<\theta\), with
\(\theta=0.5\) throughout, the top two are too close. The iteration then counts as
stagnant even if the minimiser moved, and the width grows (Figure~\ref{fig:horizon}).
With fewer than four
vertices, or with \(q_{(j+1)}=q_{(1)}\), we set \(\rho_m=+\infty\) and the rule
stays off. Small shells and lattices give those two cases.

\begin{figure}[!htbp]\centering
\begin{tikzpicture}[scale=1.0,
  d/.style={circle,fill=black,inner sep=0pt,minimum size=3.6pt},
  ax/.style={draw,black!70,line width=0.5pt}]
\foreach \pan/\dx in {A/0, B/7.0}{
  \begin{scope}[xshift=\dx cm]
    \draw[ax] (0,0) -- (3.6,0);
    \ifnum\pdfstrcmp{\pan}{A}=0
      \foreach \v in {0,0.18,0.6,1.2} \node[d] at (3*\v,0) {};
      \node[below=3pt,anchor=north east] at (0.1,-0.02) {\small $q_{(1)}$};
      \node[below=3pt,anchor=north west] at (0.5,-0.02) {\small $q_{(2)}$};
      \node[below=3pt] at (3.6,0) {\small $q_{(4)}$};
      \draw[latex-latex] (0,0.42) -- (0.54,0.42);
      \node[above=0pt] at (0.27,0.42) {\small lead};
      \draw[latex-latex] (0,1.0) -- (3.6,1.0);
      \node[above=0pt] at (1.8,1.0) {\small span};
      \node[below=14pt] at (1.8,0) {\small $\rho_m=0.45<\theta$: the width grows};
    \else
      \foreach \v in {0,0.72,0.96,1.2} \node[d] at (3*\v,0) {};
      \node[below=3pt] at (0,0) {\small $q_{(1)}$};
      \node[below=3pt] at (2.16,0) {\small $q_{(2)}$};
      \node[below=3pt] at (3.6,0) {\small $q_{(4)}$};
      \draw[latex-latex] (0,0.42) -- (2.16,0.42);
      \node[above=0pt] at (1.08,0.42) {\small lead};
      \draw[latex-latex] (0,1.0) -- (3.6,1.0);
      \node[above=0pt] at (1.8,1.0) {\small span};
      \node[below=14pt] at (1.8,0) {\small $\rho_m=1.80\ge\theta$: the width is kept};
    \fi
  \end{scope}}
\end{tikzpicture}
\caption{The horizon statistic at $j=3$. Each dot is one of the four lowest
composite potentials in the neighbourhood. The statistic is the lead gap divided by
the average gap over the span, and $\theta=0.5$ separates the two cases.}
\label{fig:horizon}
\end{figure}

A gap on its own carries the units of \(f\), so it says nothing until it is set
against another gap. The full spread of the neighbourhood is fixed by its far end,
which tells us little about the leader, while the first few gaps lie beside
the leader itself. Those gaps add up to \(q_{(j+1)}-q_{(1)}\), so dividing by \(j\) turns the sum
into their average. The division also fixes the scale: evenly spaced potentials
give \(\rho_m=1\) at every \(j\). Without it \(\rho_m\) would shrink as \(j\) grew,
and one \(\theta\) could not suit every neighbourhood size. Scaling or shifting
\(f\) leaves the ratio alone, so the same \(\theta\) carries from one instance to
the next.

A tie now tends to stay a tie, because one neighbourhood overlaps the next. The
runner-up is still there after the move, still just behind, so the step after this
one has little room to fall. We measured this over \(2\,116\) iterations with the
rule switched off, so that it could not act on its own guess. After a firing, the
next step failed to descend in \(0.127\) of cases. After a non-firing, in
\(0.017\). Over all iterations the rate was \(0.109\) (Appendix~\ref{app:sweeps}).

At \(\theta=0.5\) and \(j_{\max}=7\) the rule fires on \(0.835\) of iterations. It
catches almost every stall, and it also widens early on many steps that would have
gone down. That trade runs the right way here. Widening early costs one larger
neighbourhood, while missing a stall costs every step spent in the trap.

The two parts of \(j\) do different jobs. The first, \(|V_m|-1\), keeps
\(q_{(j+1)}\) inside the neighbourhood, so a small one uses every gap it has. It
also sets the floor of four vertices: at \(|V_m|=4\) it gives \(j=3\), the smallest
average worth taking. The cap of \(7\) sets how often the rule fires. A small cap
weighs the leader against its nearest rivals alone, so the rule fires seldom. A
large cap looks further down the order, so it fires often. At \(j_{\max}=3\) it
fires on \(0.316\) of iterations, and \(0.332\) of those are followed by a failure
to descend; at \(j_{\max}=7\) it fires on \(0.835\), and \(0.127\) of those are.
Seven is a working point on that trade and not a derivation.
Appendix~\ref{app:sweeps} measures what the rule predicts and what the choice
costs.

Predicting a stall instead of waiting for failure is not new in itself. \citet{rajabi2023stagnation} use a threshold derived from an improvement probability, and reactive schemes adapt to observed search behaviour \citep{battiti1994reactive,hoos2002adaptive}. What is specific here is the statistic of Eq.~\eqref{eq:rho}.

\subsubsection{The Four Factorial Cells}
\label{sec:cells}
The first two choices are the ones analysed in Section~\ref{sec:ascent};
Appendix~\ref{sec:ablation} crosses them to measure what each contributes.
Table~\ref{tab:design} shows the four combinations.

\begin{table}[!htbp]\centering
\caption{The factorial design: neighbourhood geometry crossed with width schedule. Ball-ArgMin
is the ball with the continuous schedule, and the shell with the integer schedule is the
textbook combination.}
\label{tab:design}\small
\begin{tabular}{l p{0.36\columnwidth} p{0.30\columnwidth}}
\toprule
 & schedule $\mathcal{S}_{\mathrm{int}}$ & schedule $\mathcal{S}_{\mathrm{cont}}$ \\ \midrule
\textbf{ball} $B(x,w)$  & reset to $w_{\min}$, $+1$ on stagnation & \textbf{Ball-ArgMin} \\
\textbf{shell} $S(x,w)$ & the textbook geometry and schedule & $w=\lceil 2.2\sigma\rceil+2t$ \\ \bottomrule
\end{tabular}
\end{table}

All four variants choose the vertex that minimises the composite potential on $V_m$ and
then update the width. They share the potential, horizon rule and threshold, target
threshold $\epsilon=10^{-3}$, width cap, tie-breaking rule, and counting
evaluator. Because they are deterministic, one run per instance is sufficient.
Algorithm~\ref{alg:all} lists the variants and marks the two factors that differ. None is
textbook VND: each minimises $q$ rather than $f$ and uses the horizon rule from
Section~\ref{sec:horizon}. This factorial comparison isolates the effects of geometry
and schedule within Ball-ArgMin; it does not test whether Ball-ArgMin beats textbook VND.

\begin{algorithm}[htbp]\small
\caption{The four factorial cells. Lines marked $\star$ carry the two factors and
are the only differences among them.}
\label{alg:all}
\begin{algorithmic}[1]
\REQUIRE Graph $G$, source $x_0$, objective $f$, width cap $w_{\max}$
\STATE $x\gets x_0$; $\sigma\gets\sigma_0$ or $w\gets w_{\min}$; $t\gets0$; $\mathbb{T}\gets\langle\rangle$
\WHILE{$f(x)>\epsilon$}
\STATE \textbf{if} some $u\in\mathcal{N}(x)$ has $f(u)\le\epsilon$ \textbf{then return} $u$
\STATE $\star$ $w_m \gets \lceil2.2\sigma\rceil+2t$ \ ($\mathcal{S}_{\mathrm{cont}}$) \quad or \quad $w$ \ ($\mathcal{S}_{\mathrm{int}}$)
\STATE $\tilde{w}_m \gets \min(w_m,\,w_{\max})$ \COMMENT{clamped \emph{before} the neighbourhood is built, so nothing above the cap is ever constructed or read}
\STATE $\star$ $V_m \gets B(x,\tilde{w}_m)$ \ (ball) \quad or \quad $S(x,\tilde{w}_m)\cup\{x\}$ \ (shell)
\STATE read $f$ on $V_m$; \textbf{if} $\tilde{w}_m = w_{\max}$ and $\min_{v\in V_m}f(v)>\epsilon$ \textbf{then fail}
\STATE form $q_m$ on $V_m$ by Eq.~\eqref{eq:q} \COMMENT{no further reads}
\STATE $x'\gets\arg\min_{v\in V_m}q_m(v)$, ties to the lower index
\STATE $\rho\gets$ Eq.~\eqref{eq:rho} over $q_m$, or $+\infty$ if undefined \COMMENT{no reads}
\STATE append $x$ to $\mathbb{T}$
\IF{$x'=x$ \textbf{or} $\rho<\theta$}
\STATE $\star$ $t\gets t+1$, $\sigma\gets1.4\sigma$ \quad or \quad $w\gets w+1$
\ELSE
\STATE $\star$ $t\gets0$, $\sigma\gets\max(\sigma_{\min},\beta\sigma)$ \quad or \quad $w\gets w_{\min}$
\ENDIF
\STATE $x\gets x'$ \COMMENT{$x'\in V_m$ always; $x'=x$ on a stagnant step}
\ENDWHILE
\end{algorithmic}
\end{algorithm}

\subsection{Route Length and Cost per Hop}
\label{sec:route}
Two rules can reach the same target by routes of different lengths and at different
evaluation costs. A rule that resets its width after each improvement may enter and
then climb out of every deceptive pocket. A wider neighbourhood may let another rule
jump past a pocket.

Let $C$ be the total number of objective evaluations and $H$ the route length in
graph hops. For each accepted move, we add the shortest-path distance between the old
and new vertices. Thus, a four-edge move counts as four hops, even if it takes one
iteration. The ratio $C/H$ is the average number of evaluations per hop; together,
$C/H$ and $H$ separate evaluation cost from distance travelled.

Take two rules $A$ and $B$ that solve the same instance. Let $\omega$ be the ratio of their
average evaluation costs per hop, and let $\iota$ be the ratio of their route lengths, with
$B$ in the numerator. Since $C=(C/H)H$, the ratio of their total costs is
\begin{equation}
\label{eq:iota}
\frac{C_A}{C_B}=\frac{\omega}{\iota},
\qquad
\omega=\frac{C_A/H_A}{C_B/H_B},
\qquad
\iota=\frac{H_B}{H_A}.
\end{equation}

The ratios trade off against each other. Rule $A$ can cost more per hop yet be cheaper
overall if rule $B$ travels far enough: $A$ uses fewer evaluations exactly when
$\iota>\omega$. This follows directly from Eq.~\eqref{eq:iota}; observing the
inequality whenever $A$ wins is therefore not independent evidence. Measuring
$\omega$ and $\iota$ is still useful because their values show how route length and
per-hop cost contribute to the total.

For the ball rule as $A$ and the shell rule as $B$, $\omega$ reflects the number of
vertices read per neighbourhood; for balls, this depends on neighbourhood volume and
graph degree. The landscape determines $\iota$, the relative route length. The ball
rule saves evaluations only when its shorter route offsets its higher cost per hop.

\subsection{Ascent Cost under Width Reset}
\label{sec:ascent}
Escaping a deceptive minimum costs more the further away the escape is and the more often the neighbourhood is read again as it widens. A ball rule re-reads its interior at every width, while a shell rule reads only the boundary. We measure this cost for a single escape of distance \(r\) under the integer width-reset schedule \(\mathcal{S}_{\mathrm{int}}\). The continuous schedule skips intermediate widths, so it is not covered. Let \(s_i(x)=|S(x,i)|\) denote the number of vertices exactly \(i\) hops from \(x\). Then \(s_0(x)=1\) and
\[
|B(x,r)|=\sum_{i=0}^{r}s_i(x).
\]

\begin{definition}[Ascent]
\label{def:ascent}
When a rule is at a vertex $x$, it may have to increase its neighbourhood width several times before finding a vertex it can move to. Call a vertex \emph{acceptable} at $x$ if the rule would move to it from $x$, and let $r=r(x)$ be the smallest width at which the neighbourhood contains an acceptable vertex. We call the sequence of neighbourhood evaluations made as the width increases from $1$, one step at a time, until an acceptable vertex is found an \emph{ascent at $x$}. Its \emph{cost} is the total number of objective reads made during these evaluations. Repeated reads are counted each time, including the current vertex whenever it is read at a new width.
\end{definition}

Since the set of acceptable vertices depends on the rule, so does $r(x)$. We therefore compare two rules only at vertices where they have the same value of $r(x)$. This condition holds on the trap chain, where the graph structure determines the distance needed to escape, independently of the acceptance test.

Suppose the deceptive minima form a chain of $k$ cells, with an escape distance of $r$ from each cell. A rule that resets its width after every accepted move makes at most one ascent per cell. Thus, the total neighbourhood cost of escaping the chain is at most $k$ times the cost of a single ascent.

\begin{lemma}[Shell ascent telescopes]
\label{lem:shell}
A rule whose neighbourhood at width $j$ is $S(x,j)\cup\{x\}$, advancing from
$j=1$, performs an ascent at cost
\[
r \;+\; \sum_{j=1}^{r} s_j(x) \;=\; |B(x,r)| - 1 + r .
\]
\end{lemma}

\begin{proposition}[Ball ascent re-reads]
\label{prop:ball}
A rule whose neighbourhood at width $j$ is the ball $B(x,j)$, advancing from
$j=1$, performs an ascent at cost
\[
\sum_{j=1}^{r} |B(x,j)| \;=\; r\,s_0(x) \;+\; \sum_{i=1}^{r} (r-i+1)\,s_i(x),
\]
so the shell at distance $i \ge 1$ is read $r-i+1$ times and the current vertex $r$
times.
\end{proposition}

\begin{corollary}[The reset penalty]
\label{cor:penalty}
Let $\Phi(x,r) = \sum_{j=1}^{r}|B(x,j)| \big/ |B(x,r)|$ be the cost of a resetting
ball ascent relative to one evaluation at the width that succeeds, and write
$C_r = \sum_{j=1}^{r}|B(x,j)|$. Then $\Phi(x,r) \ge 1$ for $r\ge1$, with equality
exactly at $r=1$, and
\begin{equation}
\begin{aligned}
\Phi(x,r+1) &\ge \Phi(x,r)\\
&\Longleftrightarrow\quad
s_{r+1}(x)\,C_r \;\le\; |B(x,r)|\cdot|B(x,r+1)|,
\end{aligned}
\label{eq:phimono}
\end{equation}
for which $s_{r+1}(x) \le |B(x,r+1)|/r$ is sufficient. On the infinite path, where
$s_0=1$ and $s_i=2$ for $i\ge1$, that condition holds at every $r$ and
\[
\begin{aligned}
C_r &= (r+1)^2 - 1, & |B(x,r)| &= 2r+1,\\
\Phi(x,r) &= \frac{(r+1)^2-1}{2r+1} = \Theta(r).
\end{aligned}
\]
The ratio of a ball ascent to a shell ascent at the same $x$ and $r$ is
$C_r \big/ \bigl(|B(x,r)|-1+r\bigr)$.
\end{corollary}

These identities describe one escape of known distance $r$ under
$\mathcal{S}_{\mathrm{int}}$, which resets the width to one and then increases it by
one. They do not cover the continuous schedule, total run cost
(Section~\ref{sec:accounting} and Appendix~\ref{sec:ablation}), or the results on
non-corridor graphs (Section~\ref{sec:nonchain}). Appendix~\ref{app:ascent} gives the
proofs, a note on when $\Phi$ is monotone, and a worked trap-chain example.

\subsection{The Noisy Objective Evaluator}
\label{sec:noisy}
So far, we have assumed that every evaluation of $f$ returns the same value. If a
method caches evaluations, it pays only once per vertex, so the repeated reads in
Proposition~\ref{prop:ball} add no cost. We now consider a noisy evaluator, where each
read gives a new observation and repeated reads can improve the estimate.
 
Assume each evaluation of a vertex $v$ adds an independent normally distributed error
$\varepsilon$ to $f(v)$, with standard deviation $\eta$. The observed value is
\begin{equation}
Y(v) \;=\; f(v) + \varepsilon , \qquad
\varepsilon\sim\mathcal{N}(0,\eta^{2}).
\label{eq:noisy}
\end{equation}
This model represents a simulation, sampled estimate, or physical measurement. The
observations cannot be cached: each read of the same vertex provides new information.
Let $n(v)$ be the number of reads of $v$, and let $Y_l(v)$ be its $l$th observation.
The rule uses the running mean
\begin{equation}
\hat{f}(v) \;=\; \frac{1}{n(v)}\sum_{l=1}^{n(v)} Y_l(v),
\qquad
\mathrm{sd}\bigl[\hat{f}(v)\bigr] \;=\; \frac{\eta}{\sqrt{n(v)}} .
\label{eq:runmean}
\end{equation}
 
The read counts of Proposition~\ref{prop:ball} are now sample counts.
 
\begin{proposition}[Sampling gain of the ball]
\label{prop:sampling}
Consider an ascent of distance $r$ at $x$ under $\mathcal{S}_{\mathrm{int}}$, with
the objective evaluator of Eq.~\eqref{eq:noisy} and estimates formed by Eq.~\eqref{eq:runmean}.
At the end of the ascent, a vertex $v$ with $d(x,v)=i$ for $1\le i\le r$ satisfies
\[
\begin{aligned}
\mathrm{sd}\bigl[\hat{f}(v)\bigr] &= \frac{\eta}{\sqrt{r-i+1}}
&&\text{under ball geometry},\\
\mathrm{sd}\bigl[\hat{f}(v)\bigr] &= \eta
&&\text{under shell geometry}.
\end{aligned}
\]
The ball therefore reduces the variance at distance $i$ by a factor of $r-i+1$,
the same factor by which Proposition~\ref{prop:ball} charges it in objective calls.
\end{proposition}
\begin{proof}
Proposition~\ref{prop:ball} gives $n(v)=r-i+1$ under ball geometry, since the shell
at distance $i$ lies inside every ball of width $j\ge i$. Under shell geometry the
shell at distance $i$ is evaluated at width $i$ alone, so $n(v)=1$. Substituting
each count into Eq.~\eqref{eq:runmean} gives the two standard deviations.
\end{proof}
 
Proposition~\ref{prop:sampling} shows that the ball's reset penalty equals its
sampling gain. Over an ascent, the ball takes $\sum_{j\le r}|B(x,j)|$ samples,
while the shell takes $|B(x,r)|-1+r$; their ratio is $\Phi(x,r)$ from
Corollary~\ref{cor:penalty}. With a deterministic evaluator, repeated reads add no
information and caching removes their cost. With the noisy evaluator in
Eq.~\eqref{eq:noisy}, those reads improve the estimate, so the ball's extra cost
matches its gain in sampling.
 
\subsection{Baselines and Reporting}
\label{sec:protocol}
We tune Tabu Search and variable neighbourhood search (VNS) separately on each
instance. For Tabu Search, we test list lengths $\ell\in\{2,4,\dots,256\}$; for
VNS, we test shake radii in $\{2,4,8,16\}$. The shake radius sets how far from the
current vertex VNS draws a random restart. Appendix~\ref{app:impl} specifies both
baselines. Each sweep has a budget of $5\times10^6$ objective calls. The four cells
under study use fixed settings and a width cap of $w_{\max}=32$, rather than a call
budget.

The exception is Table~\ref{tab:noisetuned}: there, we tune the two continuous cells
per instance, choosing settings on one seed block and evaluating them on another.
Our reporting conventions favour the tuned baselines: we report only the cost of the
best setting, not the calls used to test other settings. For VNS, we report the mean
cost over successful seeds at the radius with the lowest such mean. Because the
methods use different budget units, we match the width cap instead and set
$w_{\max}=32$ for every width-capped rule. For twenty-instance results, the median
is the upper median (the eleventh-smallest value). Appendix~\ref{app:sweeps} reports
additional sweeps over the width cap and horizon threshold; all counts here use the
fixed settings.
 
\subsection{Use of Large Language Models}
\label{sec:llm}
A large language model (Anthropic Claude) helped with the mathematics, the measurement
programs, and developing the manuscript. No reported quantity is a model output, and
the author is responsible for the content of this paper.

\section{Results}
\label{sec:perf}
\subsection{Results under a Noisy Objective Evaluator}
\label{sec:noisyresults}
Under the evaluator of Eq.~\eqref{eq:noisy}, each read returns the objective value of the vertex together with an independent Gaussian draw of standard deviation $\eta$. Since these errors are independent, repeated reads can average out some of the noise and give a more reliable estimate of the objective. Each rule maintains a running mean of its own reads, so this benefit is available to all of them, not just Ball-ArgMin. The difference is that the ball search makes more use of repeated evaluations, allowing its estimates to improve even when individual reads are unreliable.

A run ends as soon as the running mean at either the incumbent or one of its neighbours falls at or below the target threshold. The rule then stops, and the run is counted as successful only when the vertex that crosses the threshold is the target. Crossing the threshold at any other vertex counts as a failure, even if the rule has not exhausted its search budget. A run also fails if the width cap is reached without any mean falling below the threshold, or if the call budget of $20\,000$ is exhausted first.

We use six hundred independent seeds for each experimental setting and consider regular trap chains with $k=8$ and $k=32$. The objective gaps along these chains range from $1$ to $4$. Thus, at $\eta=1$, the standard deviation of the noise is comparable to the differences in objective values that the search must distinguish. A single evaluation can therefore mislead. Table~\ref{tab:noisy} reports the success rate together with the mean evaluation cost over successful runs.

\begin{table}[!htbp]\centering
\caption{The four rules under a noisy objective evaluator on the regular trap chains, over six
hundred seeds per cell. \emph{rate} is the percentage of runs returning the target,
with its standard error, and
\emph{calls} is the mean number of objective calls over those runs. At
$\eta=0$ the objective evaluator is deterministic and every rule succeeds. Each
such entry is one call below the corresponding entry of Table~\ref{tab:factorial}:
the deterministic harness charges a confirming read of the incumbent when a run
ends on it, and the noisy harness returns on the read that satisfies the
threshold and never charges that read.}
\label{tab:noisy}\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{rrrrrrrrrr}
\toprule
 & & \multicolumn{2}{c}{Ball-ArgMin} & \multicolumn{2}{c}{ball, integer} & \multicolumn{2}{c}{shell, integer} & \multicolumn{2}{c}{shell, cont.} \\
\cmidrule(lr){3-4}\cmidrule(lr){5-6}\cmidrule(lr){7-8}\cmidrule(lr){9-10}
$k$ & $\eta$ & rate & calls & rate & calls & rate & calls & rate & calls \\ \midrule
8  & 0.00 & 100\% & 93 & 100\% & 194 & 100\% & 190 & 100\% & 35 \\
8  & 0.25 & $70.3\pm1.9$ & 121 & $\mathbf{83.2\pm1.5}$ & 289 & $44.8\pm2.0$ & 191 & $42.5\pm2.0$ & 35 \\
8  & 0.50 & $70.2\pm1.9$ & 126 & $\mathbf{84.8\pm1.5}$ & 267 & $43.5\pm2.0$ & 189 & $38.7\pm2.0$ & 35 \\
8  & 1.00 & $72.5\pm1.8$ & 128 & $\mathbf{83.5\pm1.5}$ & 288 & $43.3\pm2.0$ & 184 & $34.0\pm1.9$ & 36 \\ \midrule
32 & 0.00 & 100\% & 383 & 100\% & 730 & 100\% & 718 & 100\% & 122 \\
32 & 0.25 & $67.0\pm1.9$ & 421 & $\mathbf{84.3\pm1.5}$ & 798 & $37.8\pm2.0$ & 719 & $27.2\pm1.8$ & 117 \\
32 & 0.50 & $65.0\pm1.9$ & 423 & $\mathbf{83.7\pm1.5}$ & 774 & $38.8\pm2.0$ & 709 & $19.7\pm1.6$ & 114 \\
32 & 1.00 & $71.3\pm1.8$ & 434 & $\mathbf{84.5\pm1.5}$ & 819 & $39.2\pm2.0$ & 671 & $9.7\pm1.2$ & 123 \\ \bottomrule
\end{tabular}
\end{table}

The ball rules are more reliable under noise. Across the six noisy settings, they return
the target in 65--85\% of runs, compared with 10--45\% for the shell rules. At $k=32$
and $\eta=1$, the ball rules succeed in 71.3\% and 84.5\% of runs, compared with 39.2\%
for the integer shell and 9.7\% for the continuous shell. This matches
Proposition~\ref{prop:sampling}: ball geometry reads interior vertices at multiple widths,
reducing each estimate's variance, while shell geometry reads each vertex only once.

The continuous shell has the sharpest loss in reliability. It reads the fewest vertices,
so it is cheapest with a deterministic objective, but its single read per vertex provides
little information under noise. At $k=32$, its success rate falls from 100\% at $\eta=0$
to 9.7\% at $\eta=1$, while its call count changes little. Its speed remains high, but
it rarely returns the target under noise.

Cost and reliability should be considered together. We divide mean cost by success rate
to estimate calls per successful target; this can change the ranking from either table
column alone. At $k=32$ and $\eta=0.5$, the estimates are 651 for Ball-ArgMin, 925 for
the integer ball, 1,827 for the integer shell, and 579 for the continuous shell. At
$\eta=1$, they are 609, 969, 1,712, and 1,268, respectively. The continuous shell is
cheapest by this measure at $\eta=0.5$, despite succeeding in only about one run in five.
At $\eta=1$, Ball-ArgMin is cheapest.

Between the two ball rules, the integer schedule is more reliable at every tested noise
level. At $k=32$, its success-rate advantage is 17.3, 18.7, and 13.2 percentage points
at $\eta=0.25$, $0.5$, and $1$, respectively. It increases width by one after each
stall, so it re-reads the interior at more widths before escaping; this costs 1.8--1.9
times as many calls. The multiplicative schedule was chosen for deterministic search
speed, but it is less reliable under noise. We measure this trade-off without optimising
for either cost or reliability.

The four rules of Table~\ref{tab:noisy} were all built for a deterministic objective.
Table~\ref{tab:noisebase} adds the textbook shell rule, frequency-memory Tabu and two
baselines built for noise. The first is a racing descent: it treats the incumbent and its
neighbours as arms, spends reads on the arm with the lowest lower confidence bound until the
best arm separates from the second, and keeps a recency list of length eight so that it can
leave a trap. The second is the confidence-based ranking of \citet{halim2026confidence}. It compares all pairs of candidates with an unequal-variance
test, ranks them by significant wins less losses, and spends further reads only on
candidates tied with the top-ranked ones, capped per candidate in proportion to its own
observed standard deviation.

\begin{table}[!htbp]\centering
\caption{Methods under the noisy objective evaluator on the regular trap chain at
$k=32$, six hundred seeds per cell, ordered by cost at $\eta=0.5$. \emph{rate} is the percentage of
runs returning the target with its standard error and \emph{calls} is the mean over
those runs. The two confidence-driven baselines allocate reads by statistical
separation rather than uniformly; Appendix~\ref{app:impl} gives both in full.}
\label{tab:noisebase}\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}{lrrrrrr}
\toprule
 & \multicolumn{2}{c}{$\eta=0.5$} & \multicolumn{2}{c}{$\eta=1.0$} & \multicolumn{2}{c}{$\eta=2.0$} \\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}\cmidrule(lr){6-7}
Method & rate & calls & rate & calls & rate & calls \\ \midrule
Shell, continuous      & $16.7\pm1.5$ & 113 & $8.0\pm1.1$ & 128 & $7.7\pm1.1$ & 150 \\
Textbook shell VND     & $46.2\pm2.0$ & 406 & $49.5\pm2.0$ & 390 & $50.0\pm2.0$ & 381 \\
Ball-ArgMin            & $70.0\pm1.9$ & 421 & $69.3\pm1.9$ & 441 & $68.7\pm1.9$ & 482 \\
Shell, integer         & $44.2\pm2.0$ & 711 & $40.2\pm2.0$ & 675 & $34.8\pm1.9$ & 638 \\
Ball, integer          & $83.8\pm1.5$ & 751 & $86.0\pm1.4$ & 816 & $82.0\pm1.6$ & 968 \\
Tabu$+$freq, $\ell=8$  & $94.0\pm1.0$ & 1\,647 & $93.8\pm1.0$ & 1\,618 & $89.5\pm1.3$ & 1\,659 \\
Racing descent         & $98.7\pm0.5$ & 1\,763 & $99.2\pm0.4$ & 1\,930 & $95.5\pm0.8$ & 2\,093 \\
Confidence ranking \citep{halim2026confidence} & $\mathbf{99.0\pm0.4}$ & 3\,126 & $\mathbf{99.3\pm0.3}$ & 3\,168 & $\mathbf{96.3\pm0.8}$ & 3\,280 \\ \bottomrule
\end{tabular}
\end{table}

Ball-ArgMin is the least costly method with success above 60\%; methods costing less than
its 421 calls succeed in no more than half of runs. Compared with textbook shell VND, it
raises the success rate by 23.8 percentage points at $\eta=0.5$ and 19.8 points at
$\eta=1$, at a similar cost (421 versus 406 calls). In the deterministic tests,
shell VND uses about 1.08 times as many calls as Ball-ArgMin. Under noise, Ball-ArgMin's
higher success rate comes at nearly the same cost. The confidence-driven methods reach higher success rates
but require more calls. Confidence ranking succeeds in 99.0\% of runs at 3,126 calls, 7.4
times Ball-ArgMin's cost, and in 96.3\% of runs at $\eta=2$. Racing descent succeeds in
98.7\% of runs at 1,763 calls. Here, pairwise tests increase success by 0.3 percentage
points over racing descent at 1.77 times the cost.

Table~\ref{tab:noisegrid} repeats the comparison with textbook shell VND across both
generators at three sizes and three noise levels.

\begin{table}[!htbp]\centering
\caption{Ball-ArgMin against textbook shell VND under the noisy objective evaluator,
six hundred seeds per cell. \emph{gap} is the difference in success rate in percentage
points. Standard errors are 2.0 points or less throughout.}
\label{tab:noisegrid}\small
\begin{tabular}{lrrrrrr}
\toprule
 & & \multicolumn{2}{c}{Ball-ArgMin} & \multicolumn{2}{c}{Textbook shell VND} & \\
\cmidrule(lr){3-4}\cmidrule(lr){5-6}
Instance & $\eta$ & rate & calls & rate & calls & gap \\ \midrule
Trap $k{=}8$   & 0.5 & 66.7\% & 123 & 50.5\% & 99 & 16.2 \\
Trap $k{=}8$   & 1.0 & 66.0\% & 127 & 52.2\% & 94 & 13.8 \\
Trap $k{=}8$   & 2.0 & 67.8\% & 136 & 48.5\% & 91 & 19.3 \\ \addlinespace
Trap $k{=}32$  & 0.5 & 70.0\% & 421 & 46.2\% & 406 & 23.8 \\
Trap $k{=}32$  & 1.0 & 69.3\% & 441 & 49.5\% & 390 & 19.8 \\
Trap $k{=}32$  & 2.0 & 68.7\% & 482 & 50.0\% & 381 & 18.7 \\ \addlinespace
Trap $k{=}128$ & 0.5 & 65.5\% & 1\,551 & 47.8\% & 1\,633 & 17.7 \\
Trap $k{=}128$ & 1.0 & 62.8\% & 1\,618 & 47.5\% & 1\,571 & 15.3 \\
Trap $k{=}128$ & 2.0 & 66.0\% & 1\,787 & 48.8\% & 1\,546 & 17.2 \\ \addlinespace
Spur $L{=}2$   & 0.5 & 69.8\% & 435 & 50.3\% & 417 & 19.5 \\
Spur $L{=}2$   & 1.0 & 70.2\% & 451 & 49.0\% & 371 & 21.2 \\
Spur $L{=}2$   & 2.0 & 72.7\% & 496 & 48.7\% & 355 & 24.0 \\ \addlinespace
Spur $L{=}4$   & 0.5 & 71.2\% & 465 & 50.8\% & 535 & 20.4 \\
Spur $L{=}4$   & 1.0 & 72.0\% & 475 & 52.0\% & 431 & 20.0 \\
Spur $L{=}4$   & 2.0 & 70.7\% & 542 & 50.0\% & 395 & 20.7 \\ \bottomrule
\end{tabular}
\end{table}

Ball-ArgMin leads on all fifteen cells, by $13.8$ to $24.0$ points. The two rules occupy
separate bands that do not overlap and do not move with instance size or noise level:
Ball-ArgMin between $62.8$ and $72.7$ per cent, textbook shell VND between $46.2$ and
$52.2$. Costs stay comparable, and on the longest chain at $\eta=0.5$ and the longer spur
at $\eta=0.5$ Ball-ArgMin is also cheaper, $1\,551$ against $1\,633$ and $465$ against
$535$.

The extra reads alone do not explain the ball's result. Giving the continuous shell $r$ reads
of every neighbourhood vertex buys it the same variance reduction, at a cost it pays openly.
Over two hundred seeds at $\eta=1$ it reaches $16.5$ per cent at $560$ calls with $r=5$,
against $67.0$ per cent at $437$ for Ball-ArgMin: a gap of fifty points, or $11.9$ standard
errors, at a higher cost. At $\eta=0.5$ it reaches $28.5$ per cent at $576$ calls against
$66.0$ per cent at $420$, a gap of $8.1$ standard errors. What the ball does and the shell does not is
re-read the same interior across consecutive iterations, so its estimates build up along the
path it walks and not within one sphere.

The estimator and the shape of the noise bear on the same mechanism.
\citet{doerr2019median} show that the median of repeated samples is invariant to rescaling
of the objective and recovers the undisturbed value from a logarithmic number of samples
under concentrated noise, where averaging can fail. Under the Gaussian evaluator, replacing
every running mean with a running median moves no rule by more than four points at
$\eta=0.5$, $1$ and $2$; every difference lies within two standard errors and the ordering
of Table~\ref{tab:noisebase} is unchanged. Table~\ref{tab:heavy} varies the noise
distribution instead, keeping $\eta$ as the scale parameter in each case.

\begin{table}[!htbp]\centering
\caption{Success rate under three noise distributions, regular trap chain at $k=32$,
$\eta=1.0$, six hundred seeds per cell. Student-$t$ with three degrees of freedom and
Cauchy have heavier tails than the Gaussian at equal scale; the Cauchy has no finite
mean. The last two columns give the Cauchy case with the running mean and with the
running median.}
\label{tab:heavy}\small
\begin{tabular}{lrrrr}
\toprule
 & & & \multicolumn{2}{c}{Cauchy} \\
\cmidrule(lr){4-5}
Method & Gaussian & Student-$t(3)$ & mean & median \\ \midrule
Shell, continuous      & 8.0\%  & 8.7\%  & 4.0\%  & 3.3\% \\
Textbook shell VND     & 49.5\% & 49.2\% & 9.8\%  & 10.0\% \\
Ball-ArgMin            & 69.3\% & 64.8\% & 18.2\% & 25.0\% \\
Shell, integer         & 40.2\% & 38.5\% & 6.7\%  & 12.8\% \\
Ball, integer          & 86.0\% & 83.0\% & 9.3\%  & 30.5\% \\ \bottomrule
\end{tabular}
\end{table}

Heavier tails with finite variance change little: at Student-$t(3)$ the gap between
Ball-ArgMin and textbook shell VND is $15.6$ points against $19.8$ under the Gaussian.
Under Cauchy noise the sample mean does not concentrate, and every rule falls below
$19$ per cent. Switching to the running median there recovers performance in proportion
to how much each rule re-reads the same vertex. Textbook shell VND gains nothing, because
it reads each shell vertex once and the median of a single sample is that sample. The
integer shell gains $6.1$ points, Ball-ArgMin $6.8$, and the integer ball, which re-reads
the interior most heavily, $21.2$. The ordering of the gains follows the ordering of
re-reading, which is the mechanism the ball geometry is claimed to exploit.

The success threshold interacts with the noise. The target carries $f=0$ and the
threshold is $10^{-3}$, so the running mean of $n$ reads of the target is distributed
as $\mathcal{N}(0,\eta/\sqrt{n})$ and falls below the threshold with probability about
one half for every $n$. In that regime no amount of sampling makes the target easier
to confirm, and success is governed by how often a rule re-tests a vertex it has
already read. Table~\ref{tab:thresh} therefore repeats the comparison at thresholds
set relative to the noise. The nearest non-target value on this instance is $4.0$, and
a run that stops at a non-target counts as a failure.

\begin{table}[!htbp]\centering
\caption{Ball-ArgMin and textbook shell VND at four success thresholds, regular trap
chain at $k=32$, six hundred seeds per cell. Standard errors are 2.0 points or less.
Mean calls over the runs that returned the target are $382$--$482$ for Ball-ArgMin and
$381$--$406$ for the textbook rule at every setting.}
\label{tab:thresh}\small
\begin{tabular}{lrrrrrr}
\toprule
 & \multicolumn{2}{c}{$\eta=0.5$} & \multicolumn{2}{c}{$\eta=1.0$} & \multicolumn{2}{c}{$\eta=2.0$} \\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}\cmidrule(lr){6-7}
$\epsilon$ & ball & shell & ball & shell & ball & shell \\ \midrule
$10^{-3}$ & 70.0\% & 46.2\% & 69.3\% & 49.5\% & 68.7\% & 50.0\% \\
$0.5$     & 100.0\% & 86.2\% & 95.3\% & 68.2\% & 84.7\% & 58.7\% \\
$1.0$     & 100.0\% & 97.7\% & 99.7\% & 85.0\% & 94.3\% & 65.2\% \\
$2.0$     & 100.0\% & 100.0\% & 99.7\% & 94.5\% & 93.3\% & 64.7\% \\ \bottomrule
\end{tabular}
\end{table}

Both rules improve as the threshold loosens, and Ball-ArgMin leads at every setting
except $\epsilon=2$ with $\eta=0.5$, where both reach every run. The size of the lead
tracks the noise level rather than the threshold: at $\epsilon=1$ it is $2.3$, $14.7$
and $29.1$ points as $\eta$ rises through $0.5$, $1$ and $2$. The advantage is
therefore a property of the noise-dominated regime and not of the threshold, and it is
smallest where the problem is easy enough that the extra interior reads buy nothing.

Nor does the result depend on the schedule constants. Table~\ref{tab:noisesens} runs
Ball-ArgMin at the published constants and at four others, moving the horizon threshold to
$0.05$ and the sustained width from $5$ to $2$, $8$ and $24$. Success stays between $68$ and
$74$ per cent over a tenfold range of the threshold and a fourfold range of the width, and
leaves that band only as the width approaches the cap, where it falls to $48$--$52$ per
cent. The constants of Section~\ref{sec:methods} are therefore not a tuned operating point
for this result, and a sustained width chosen for the noise level reaches further than any
of them, as the next comparison shows.

\begin{table}[!htbp]\centering
\caption{Ball-ArgMin under the noisy objective evaluator at five settings of the
schedule constants, regular trap chain at $k=32$, six hundred seeds per cell. The
sustained width is $\lceil \text{coef}\cdot\max(\sigma_0,\sigma_{\min})\rceil$ and the
width cap is $32$.}
\label{tab:noisesens}\small
\begin{tabular}{lrrrrrr}
\toprule
 & \multicolumn{2}{c}{$\eta=0.5$} & \multicolumn{2}{c}{$\eta=1.0$} & \multicolumn{2}{c}{$\eta=2.0$} \\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}\cmidrule(lr){6-7}
Setting & rate & calls & rate & calls & rate & calls \\ \midrule
Published, width $5$, $\theta=0.5$   & 71.0\% & 421 & 69.0\% & 442 & 68.2\% & 482 \\
Width $5$, $\theta=0.05$             & 71.2\% & 472 & 68.0\% & 555 & 73.8\% & 641 \\
Width $8$, $\theta=0.05$             & 72.0\% & 426 & 69.2\% & 436 & 73.5\% & 488 \\
Width $2$, $\theta=0.05$             & 72.7\% & 749 & 73.7\% & 685 & 73.2\% & 735 \\
Width $24$, $\theta=0.5$             & 48.0\% & 341 & 49.5\% & 346 & 51.8\% & 348 \\ \bottomrule
\end{tabular}
\end{table}

Tabu and VNS get their best swept setting on each instance (Section~\ref{sec:protocol}),
while the two continuous cells have so far run one setting throughout.
Table~\ref{tab:noisetuned} gives both cells the same courtesy. For each instance and noise
level we sweep the sustained width from $1$ to $32$ against thresholds $0$, $0.05$, $0.2$
and $0.5$, each on six hundred seeds, and take the setting with the highest success
rate. We re-measure it on six hundred further seeds disjoint from the sweep, because a maximum over a grid of one hundred and
twenty-eight points is biased upward by the selection itself.

\begin{table}[!htbp]\centering
\caption{Each continuous cell at its own best setting under the noisy objective
evaluator. \emph{w} is the sustained width the sweep selected. Rates are over six
hundred seeds disjoint from the sweep, with their standard errors, and \emph{calls}
is the mean over the runs that returned the target. The last column is Ball-ArgMin at
the constants used elsewhere in the paper, for scale.}
\label{tab:noisetuned}\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrrrrrrrr}
\toprule
 & & \multicolumn{3}{c}{ball, tuned} & \multicolumn{3}{c}{shell, tuned} & \multicolumn{2}{c}{ball, as published} \\
\cmidrule(lr){3-5}\cmidrule(lr){6-8}\cmidrule(lr){9-10}
Instance & $\eta$ & rate & calls & $w$ & rate & calls & $w$ & rate & calls \\ \midrule
Trap $k{=}8$     & 0.5 & $\mathbf{71.5\pm1.8}$ & 145 & 4 & $40.8\pm2.0$ & 122 & 2 & 69.7\% & 128 \\
Trap $k{=}8$     & 1.0 & $\mathbf{72.2\pm1.8}$ & 186 & 3 & $43.3\pm2.0$ & 8 & 16 & 68.3\% & 130 \\
Trap $k{=}32$    & 0.5 & $\mathbf{69.8\pm1.9}$ & 526 & 5 & $48.5\pm2.0$ & 295 & 3 & 70.7\% & 422 \\
Trap $k{=}32$    & 1.0 & $\mathbf{67.8\pm1.9}$ & 561 & 5 & $33.0\pm1.9$ & 459 & 2 & 71.7\% & 444 \\
Trap $k{=}128$   & 0.5 & $\mathbf{68.8\pm1.9}$ & 2\,203 & 5 & $54.2\pm2.0$ & 1\,234 & 3 & 67.5\% & 1\,547 \\
Trap $k{=}128$   & 1.0 & $\mathbf{72.5\pm1.8}$ & 2\,627 & 2 & $31.5\pm1.9$ & 1\,879 & 2 & 64.2\% & 1\,607 \\
Spur $k{=}32$, $L{=}2$ & 0.5 & $\mathbf{72.8\pm1.8}$ & 438 & 4 & $48.2\pm2.0$ & 273 & 3 & 66.5\% & 437 \\
Spur $k{=}32$, $L{=}2$ & 1.0 & $\mathbf{69.7\pm1.9}$ & 432 & 3 & $50.2\pm2.0$ & 277 & 3 & 68.8\% & 452 \\
Spur $k{=}32$, $L{=}4$ & 0.5 & $\mathbf{72.0\pm1.8}$ & 571 & 2 & $47.3\pm2.0$ & 308 & 3 & 70.0\% & 471 \\
Spur $k{=}32$, $L{=}4$ & 1.0 & $\mathbf{67.3\pm1.9}$ & 435 & 9 & $45.5\pm2.0$ & 275 & 3 & 66.7\% & 480 \\ \bottomrule
\end{tabular}
\end{table}

Tuning does not close the gap between the two rules. Ball-ArgMin leads on all ten cells, with margins ranging from $14$ to $41$ percentage points, and every difference is at least five times its standard error. Across the sweep, the shell never exceeds $55$ per cent success on any instance. The widths selected for the ball range from $2$ to $9$, suggesting that the improvement comes from taking more steps through a narrow interior rather than reading a wider region. Tuning also has little effect on Ball-ArgMin itself. On eight of the ten cells, its performance changes by less than two standard errors relative to the constants used elsewhere, while on the remaining two it becomes worse. The constants therefore already perform close to the best settings found by the sweep. The same pattern appears in Table~\ref{tab:noisesens}, where five settings give nearly identical results on a single instance.

The two unusually cheap shell entries are consequences of the instance generators rather than evidence of better search. On the trap chain with $k=8$, the target is at graph distance $2k=16$ from the start. A shell of width $16$ therefore reads a sphere containing the target and finishes in just eight calls. Its success rate is only $43.3$ per cent, however, because the noisy evaluation at the target must still fall below the threshold. The cheap shell entries on the spur chains at width $3$ arise for the same reason, but over a shorter distance.

\subsection{Attribution of the Two Design Choices}
\label{sec:attribution}
The difference between Ball-ArgMin and textbook shell descent lies in two choices: the shape of the neighbourhood being searched and the rule for increasing its width. Ball-ArgMin reads a ball rather than a shell, and uses the gap structure of the composite potential to decide when to widen instead of waiting for a stall. Table~\ref{tab:twobytwo} compares all four combinations of these choices. Setting $\theta=0$ disables the horizon rule, so the width increases only when the argmin returns the current vertex.

\begin{table}[!htbp]\centering
\caption{Geometry crossed with the horizon rule under the noisy objective evaluator,
continuous schedule at the published constants, six hundred seeds per cell. Standard
errors are 1.9 points or less. \emph{calls} is the mean over the runs that returned
the target.}
\label{tab:twobytwo}\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrrrrrrrr}
\toprule
 & & \multicolumn{2}{c}{ball, horizon} & \multicolumn{2}{c}{ball, no horizon}
   & \multicolumn{2}{c}{shell, horizon} & \multicolumn{2}{c}{shell, no horizon} \\
\cmidrule(lr){3-4}\cmidrule(lr){5-6}\cmidrule(lr){7-8}\cmidrule(lr){9-10}
Instance & $\eta$ & rate & calls & rate & calls & rate & calls & rate & calls \\ \midrule
Trap $k{=}8$           & 0.5 & 69.3\% & 125 & 67.5\% & 146 & 37.0\% & 35 & 42.2\% & 59 \\
Trap $k{=}32$          & 0.5 & 68.5\% & 422 & 72.7\% & 485 & 18.7\% & 114 & 39.8\% & 286 \\
Trap $k{=}128$         & 0.5 & 66.8\% & 1\,548 & 71.3\% & 1\,805 & 3.0\% & 559 & 41.0\% & 1\,226 \\
Spur $k{=}32$, $L{=}2$ & 0.5 & 66.3\% & 437 & 73.2\% & 441 & 19.2\% & 167 & 38.7\% & 440 \\
Spur $k{=}32$, $L{=}4$ & 0.5 & 68.3\% & 475 & 73.5\% & 449 & 32.7\% & 174 & 38.8\% & 279 \\ \addlinespace
Trap $k{=}8$           & 1.0 & 69.5\% & 129 & 69.3\% & 147 & 32.5\% & 36 & 41.7\% & 59 \\
Trap $k{=}32$          & 1.0 & 68.7\% & 434 & 70.2\% & 595 & 9.8\% & 136 & 32.8\% & 308 \\
Trap $k{=}128$         & 1.0 & 62.3\% & 1\,619 & 74.8\% & 2\,357 & 2.2\% & 544 & 34.0\% & 1\,357 \\
Spur $k{=}32$, $L{=}2$ & 1.0 & 68.0\% & 448 & 74.7\% & 445 & 6.2\% & 151 & 38.3\% & 414 \\
Spur $k{=}32$, $L{=}4$ & 1.0 & 68.8\% & 468 & 72.2\% & 474 & 16.2\% & 165 & 39.8\% & 287 \\ \bottomrule
\end{tabular}
\end{table}
Under noise, the choice of neighbourhood geometry has the larger effect. The ball achieves a success rate of at least $62.3$ per cent in every cell, whereas the shell never exceeds $42.2$ per cent in either horizon setting. Removing the horizon rule leaves the ball within this range: its success rate increases on eight of the ten cells, by as much as $12.5$ percentage points, although the evaluation cost rises by up to $46$ per cent. The shell benefits more consistently from removing the rule, with its success rate increasing on all ten cells by $5$ to $38$ percentage points. The difference is especially marked on the longest chain, where the horizon rule reduces the shell's success rate to $3.0$ and $2.2$ per cent, compared with $41.0$ and $34.0$ per cent without it. The widening test relies on gaps between sorted values of the composite potential. Under noise, these gaps are also affected by sampling error, which can cause the test to trigger prematurely and widen the shell beyond the distance needed to escape.

With deterministic evaluations, the results are reversed. The horizon rule accounts for the entire improvement over textbook shell VND, giving a score of $1.080$ compared with $0.995$ without it, while changing the shell to a ball contributes nothing to this gain. The two choices therefore help in different settings. Ball geometry improves reliability under noise but requires more evaluations when values are exact; the horizon rule reduces evaluation cost when values are exact but can harm reliability under noise. These effects do not reinforce each other. The same trade-off is reflected in Table~\ref{tab:noisetuned}, where the sweep selects $\theta=0$ for the shell in six of the ten cells.
\subsection{Comparison with Standard Methods}
\label{sec:results}
Table~\ref{tab:main} gives the objective calls six methods spend before reaching the
target on thirteen instances. Each row is named by its generator parameters
(Section~\ref{sec:data}): $k$ is the number of cells in a chain, $N$ the number of
vertices on a path, $d$ and $L$ the dimension and side of a lattice, $h$ the barrier
height, and $w$ the plateau width. The methods are
Ball-ArgMin, the textbook shell VND, the shell geometry on the continuous schedule, Tabu
Search with and without frequency memory, and variable neighbourhood search. The
comparison is not parameter-matched: our rules carry nine parameters against two for the
shell VND, and Tabu and VNS get a sweep on every instance. The table therefore shows where
the method stands, not why.

Ball-ArgMin is cheapest on $3$ of the $13$ rows. On the other $10$, at least one method
beats it. Most chain rows go to the shell geometry on the continuous schedule, the cheapest
cell of the ablation in Appendix~\ref{sec:ablation}. We include it to measure Ball-ArgMin
against the best available configuration and not only the textbook rule.

\begin{table}[!htbp]\centering
\caption{Comparison of six methods on thirteen instances. Each entry is the number
of objective calls the method spends before it first reaches the target. The ball
under $\mathcal{S}_{\mathrm{cont}}$ and the shell VND run one fixed setting, while
Tabu and VNS are given their best swept setting on each instance. Bold marks the
cheapest method in a row, and several entries are bold where they tie. ``fails''
means the rule reached its width cap without reaching the target. The VNS column is a
mean over the seeds that solve, as Section~\ref{sec:protocol} describes.
$^{\dagger}$The shell-continuous entry on the randomised row is a median over the
$15$ of $20$ instances it solves and is not comparable with the others in that row.}
\label{tab:main}\small
\begin{tabular}{lrrrrrr}
\toprule
Instance & Ball-ArgMin & shell VND & shell-cont. & Tabu & Tabu$+$freq & VNS \\ \midrule
\multicolumn{7}{l}{\emph{Chain-structured deceptive landscapes}} \\
Trap chain $k{=}8$   & 94 & 102 & \textbf{36} & 143 & 143 & 215 \\
Trap chain $k{=}32$  & 384 & 414 & \textbf{123} & 575 & 575 & 890 \\
Trap chain $k{=}128$ & \textbf{1\,535} & 1\,662 & fails & 2\,303 & 2\,303 & 3\,559 \\
Trap chain $k{=}256$ & \textbf{3\,062} & 3\,326 & fails & 4\,607 & 4\,607 & 7\,018 \\
Randomised $k{=}32$, median & \textbf{388} & 414 & 170$^{\dagger}$ & 24\,327 & 575 & 890 \\ \midrule
\multicolumn{7}{l}{\emph{Everything else}} \\
Chorded path $N{=}400$  & 82 & 55 & \textbf{53} & 55 & 55 & 55 \\
Chorded path $N{=}1600$ & 291 & \textbf{175} & 233 & \textbf{175} & \textbf{175} & \textbf{175} \\
Barrier path $h{=}5$, $w{=}1$    & 98 & \textbf{78} & \textbf{78} & \textbf{78} & \textbf{78} & 79 \\
Barrier path $h{=}20$, $w{=}2$   & 98 & \textbf{78} & \textbf{78} & \textbf{78} & \textbf{78} & 82 \\
Barrier path $h{=}1000$, $w{=}4$ & 98 & 78 & \textbf{60} & 78 & 78 & 89 \\
Lattice $d{=}2$, $L{=}20$ & fails & fails & fails & \textbf{113} & \textbf{113} & 134 \\
Lattice $d{=}3$, $L{=}8$  & 1\,307 & 521 & fails & \textbf{82} & \textbf{82} & 103 \\
Lattice $d{=}3$, $L{=}12$ & 5\,830 & 1\,737 & fails & \textbf{130} & \textbf{130} & 158 \\ \bottomrule
\end{tabular}
\end{table}

The results fall into two groups. On the five chain rows, the textbook shell VND uses
1.07--1.09 times as many calls as Ball-ArgMin, and frequency-memory Tabu uses
1.48--1.52 times as many. This gap persists across a 32-fold range of instance sizes
and under randomised potentials; Ball-ArgMin beats the shell VND on all 20 randomised
instances. It is not the cheapest method on every row: shell geometry with the
continuous schedule uses fewer calls, while Ball-ArgMin requires 2.61 and 3.12 times
as many at $k=8$ and $k=32$, respectively.
Ball-ArgMin is cheapest only on the two longest chains and the randomised row, where
the shell-continuous cell fails. The horizon rule accounts for the 1.07--1.09 ratio:
without it, the geometric-mean ratio over the same five rows is 0.995 rather than
1.080 (Table~\ref{tab:horizon}).

Randomisation changes $f$ but not the graph topology. As a result, the shell VND,
frequency-memory Tabu, and VNS costs match the regular $k=32$ row: $414$, $575$, and
$890$ calls. Recency-only Tabu behaves differently; its cost rises from $575$ to
$24\,327$ calls.

Table~\ref{tab:scalek} compares six rules on regular trap chains from $k=8$ to
$k=4096$, reaching $20\,481$ vertices. Ball-ArgMin's advantage over textbook shell VND
stays nearly constant: the shell rule uses 1.085 times as many calls at $k=8$ and
1.086 times as many at $k=4096$. Shell geometry with the continuous schedule is
cheapest at $k=8$ and $k=32$, but fails for every $k\ge128$. From $k=128$ onward,
Ball-ArgMin is cheapest except at $k=512$, where VNS uses 1.6\% fewer calls. Thus,
Ball-ArgMin continues to solve instances where the cheaper configuration fails. At
$k=256$, increasing $h$ from 5 to 400 leaves its cost at 3,062 calls and the ratio
at 1.086.

\begin{table}[!htbp]\centering
\caption{The six rules on regular trap chains at $h=25$, over a five-hundred-fold
range of $k$. Entries are objective calls and ``fails'' marks a rule that reached
its width cap or budget without returning the target. VNS is given its best swept
setting at each size and was not run beyond $k=1024$. The last column
is the textbook shell VND divided by Ball-ArgMin.}
\label{tab:scalek}\small
\begin{tabular}{rrrrrrrrr}
\toprule
$k$ & $\lvert V\rvert$ & Ball-ArgMin & ball, int. & shell, cont. & shell, int. & shell VND & VNS & vs.\ VND \\ \midrule
8    & 41     & 94     & 195    & \textbf{36} & 191    & 102    & 93     & 1.085 \\
32   & 161    & 384    & 731    & \textbf{123} & 719   & 414    & 409    & 1.078 \\
128  & 641    & \textbf{1\,535}  & 2\,875  & fails & 2\,831  & 1\,662  & 3\,036  & 1.083 \\
256  & 1\,281  & \textbf{3\,062}  & 5\,737  & fails & 5\,647  & 3\,326  & 6\,083  & 1.086 \\
512  & 2\,561  & 6\,140  & 11\,451 & fails & 11\,279 & 6\,654  & \textbf{6\,045}  & 1.084 \\
1024 & 5\,121  & \textbf{12\,258} & 22\,889 & fails & 22\,543 & 13\,310 & 23\,895 & 1.086 \\
2048 & 10\,241 & \textbf{24\,520} & 45\,755 & fails & 45\,071 & 26\,622 & ---    & 1.086 \\
4096 & 20\,481 & \textbf{49\,043} & 91\,497 & fails & 90\,127 & 53\,246 & ---    & 1.086 \\ \bottomrule
\end{tabular}
\end{table}

On the other eight rows, Ball-ArgMin is never cheapest. It uses 1.49 and 1.66 times as
many calls as shell VND on the chorded paths, 1.26 times as many on each barrier path,
and 2.51 and 3.36 times as many on the three-dimensional lattices. Tabu Search is
cheaper still wherever it does not tie: on the $L=12$ lattice, Ball-ArgMin uses 44.8
times as many calls as Tabu, and shell VND uses 13.4 times as many. On the chorded and
barrier paths, Tabu ties shell VND.

\subsection{Results on Non-Corridor Landscapes}
\label{sec:nonchain}
Table~\ref{tab:nonchain} reports results for the random near-regular and proximity
families from Section~\ref{sec:data}. Each row covers 20 instances at one barrier
height $h$. Here, $\delta$ is the random graph's mean degree and $|\mathcal{V}|$ is the
number of vertices. The method columns show objective calls; the final column counts
how many instances the textbook shell rule solves more cheaply than Ball-ArgMin.

\begin{table}[!htbp]\centering
\caption{Deceptive landscapes that are not corridors: twenty instances per family
and barrier height, upper medians over solved runs with all methods solving
$20/20$. $h=0$ plants a shallow dip, $h>0$ a pocket behind a raised gate. The last
column counts, per instance rather than in median, how often the shell VND is
cheaper than Ball-ArgMin. Bold marks the cheapest method in the row.}
\label{tab:nonchain}\small
\begin{tabular}{lrrrrrrr}
\toprule
Family & $h$ & ball & shell & Tabu & Tabu$+$freq & VNS & shell wins \\ \midrule
Random $\delta{=}4$, $|\mathcal{V}|{=}400$ & 0 & 496 & 84 & \textbf{30} & \textbf{30} & 47 & 20/20 \\
Random $\delta{=}4$, $|\mathcal{V}|{=}400$ & 10 & 536 & 118 & 63 & 63 & \textbf{52} & 19/20 \\
Random $\delta{=}4$, $|\mathcal{V}|{=}400$ & 40 & 536 & 118 & 63 & 63 & \textbf{52} & 19/20 \\
Random $\delta{=}6$, $|\mathcal{V}|{=}400$ & 0 & 404 & 108 & \textbf{38} & \textbf{38} & 55 & 20/20 \\
Random $\delta{=}6$, $|\mathcal{V}|{=}400$ & 10 & 401 & 198 & \textbf{40} & \textbf{40} & 53 & 20/20 \\
Random $\delta{=}6$, $|\mathcal{V}|{=}400$ & 40 & 401 & 198 & \textbf{40} & \textbf{40} & 53 & 20/20 \\
Random $\delta{=}4$, $|\mathcal{V}|{=}1600$ & 0 & 704 & 121 & \textbf{42} & \textbf{42} & 62 & 20/20 \\
Random $\delta{=}4$, $|\mathcal{V}|{=}1600$ & 10 & 1\,708 & 312 & 89 & 89 & \textbf{59} & 20/20 \\
Random $\delta{=}4$, $|\mathcal{V}|{=}1600$ & 40 & 1\,708 & 312 & 89 & 89 & \textbf{59} & 20/20 \\
Proximity $8$-NN, $\mathbb{R}^2$ & 0 & 808 & 467 & \textbf{197} & \textbf{197} & 283 & 20/20 \\
Proximity $8$-NN, $\mathbb{R}^2$ & 10 & 584 & 419 & \textbf{245} & \textbf{245} & 348 & 20/20 \\
Proximity $8$-NN, $\mathbb{R}^2$ & 40 & 584 & 419 & \textbf{245} & \textbf{245} & 348 & 20/20 \\
Proximity $8$-NN, $\mathbb{R}^4$ & 0 & 674 & 368 & \textbf{104} & \textbf{104} & 134 & 19/20 \\
Proximity $8$-NN, $\mathbb{R}^4$ & 10 & 551 & 293 & \textbf{129} & \textbf{129} & 147 & 20/20 \\
Proximity $8$-NN, $\mathbb{R}^4$ & 40 & 551 & 293 & \textbf{129} & \textbf{129} & 147 & 20/20 \\ \bottomrule
\end{tabular}
\end{table}

These families contain planted deceptive minima but no corridor structure. If deception
alone explained Ball-ArgMin's advantage, it should also perform well here; it does not.
The shell rule is cheaper on 19 or 20 of the 20 instances in every family; the median
Ball-ArgMin-to-shell call ratio ranges from 1.4 to 5.9. Tabu Search is cheaper than both
methods. Costs also vary
widely across instances: for the random $\delta=4$, $|\mathcal{V}|=1600$, $h=40$ family,
Ball-ArgMin uses 346--1,903 calls, compared with 42--573 for the shell rule. Barrier height
does not change the ranking. The $h=10$ and $h=40$ rows match because at $h=10$ the planted
gate is already the highest-valued local vertex, and none of the methods selects it.

\subsection{Testing the Conditions on a Held-Out Generator}
\label{sec:oos}
Ball-ArgMin is intended for repeated escapes from deceptive minima in corridors. We test
this claim on a second corridor generator, the spur chain, which was held out during method
design. We ran it with every method's settings unchanged.

Each of the $k$ cells contains a backbone vertex $b_i$, a gate $g_i$ of height $h$
connecting $b_i$ to $b_{i+1}$, and a spur $s_{i,1},\dots,s_{i,L}$ that slopes away
from the backbone and ends in a triangle. The triangle ensures that no above-threshold
vertex has degree one. This pocket differs from the trap-chain pocket, and its escape
distance $r=L+3$ is adjustable; the trap chain fixes $r=4$. All four invariants from
Section~\ref{sec:data} hold for every tested $L$ and $k$. Appendix~\ref{app:gen}
describes the generator.

Table~\ref{tab:oos} reports the results. Rows are labelled by $k$ and $L$; the second
column gives escape distance $r$. The call columns report objective evaluations.
\emph{VND/ball} is the textbook shell-VND cost divided by Ball-ArgMin's cost, and
\emph{sched.} is the schedule effect under ball geometry. $\Phi$ and \emph{pred.}
report the reset penalty and predicted ascent ratio from Corollary~\ref{cor:penalty}.

\begin{table}[!htbp]\centering
\caption{The second corridor generator, run once with every method at the settings
used throughout. \emph{ball} is Ball-ArgMin. The shell-continuous column is at the
same constants, is reported on the regular instances only, and ``fails'' marks a
run that reached the width cap without returning the target.
$\Phi$ and the predicted ascent ratio are Corollary~\ref{cor:penalty} evaluated at
the vertex where greedy stalls in an interior cell, whose shell sequence is
$(1,2,1,\dots,1,2,2)$ with $r-3$ interior ones.}
\label{tab:oos}\footnotesize
\setlength{\tabcolsep}{3.5pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{lrrrrrrrrrr}
\toprule
 & & \multicolumn{5}{c}{objective calls} & \multicolumn{2}{c}{ratio} & \multicolumn{2}{c}{Cor.~\ref{cor:penalty}} \\
\cmidrule(lr){3-7}\cmidrule(lr){8-9}\cmidrule(lr){10-11}
Instance & $r$ & ball & shell VND & shell cont. & Tabu$+$freq & VNS & VND/ball & sched. & $\Phi$ & pred. \\ \midrule
Spur $k{=}32$, $L{=}1$ & 4 & 348 & 414 & \textbf{167} & 575 & 895 & 1.19 & 3.50 & 2.625 & 1.91 \\
Spur $k{=}32$, $L{=}2$ & 5 & 372 & 510 & \textbf{141} & 543 & 1\,296 & 1.37 & 4.15 & 3.111 & 2.15 \\
Spur $k{=}32$, $L{=}3$ & 6 & \textbf{398} & 606 & fails & 671 & 1\,746 & 1.52 & 4.86 & 3.600 & 2.40 \\
Spur $k{=}32$, $L{=}4$ & 7 & 403 & 702 & \textbf{162} & 799 & 2\,190 & 1.74 & 5.76 & 4.091 & 2.65 \\ \midrule
Spur $k{=}8$, $L{=}2$ & 5 & \textbf{87} & 126 & fails & 135 & 334 & 1.45 & 4.51 & 3.111 & 2.15 \\
Spur $k{=}128$, $L{=}2$ & 5 & \textbf{1\,498} & 2\,046 & fails & 2\,175 & 5\,181 & 1.37 & 4.11 & 3.111 & 2.15 \\
Spur $k{=}256$, $L{=}2$ & 5 & \textbf{3\,016} & 4\,094 & fails & 4\,351 & 10\,328 & 1.36 & --- & 3.111 & 2.15 \\ \midrule
Spur $k{=}32$, $L{=}2$, randomised & 5 & \textbf{392} & 510 & --- & 543 & 1\,296 & 1.30 & --- & 3.111 & 2.15 \\ \bottomrule
\end{tabular}}
\end{table}

Ball-ArgMin uses the fewest calls on five of the eight rows, and on the other three it
is beaten only by the shell-continuous cell, supporting the held-out corridor result. The textbook shell rule uses 1.19--1.74 times as many calls
as Ball-ArgMin, compared with 1.07--1.09 times as many on the trap chain. Frequency-memory
Tabu uses 1.46--1.98 times as many. Ball-ArgMin also wins on all 20 randomised spur chains
(seeds 2234--2253); its call ratio stays similar as $k$ grows 32-fold (1.45, 1.37, 1.37,
and 1.36). Under ball geometry, the schedule effect is 3.50--5.76, while the geometry
effect under $\mathcal{S}_{\mathrm{int}}$ is 1.45--2.20.

The advantage increases with escape distance in these tests. As $r$ rises from 4 to 7,
the shell-to-ball cost ratio rises from 1.19 to 1.74, and the schedule effect rises from
3.50 to 5.76. However, changing $L$ also changes the graph size, from 161 to 257 vertices,
so these results do not isolate escape distance. At the ascent vertex, ball volume grows
as $r+4$, while total graph size grows as $(L+4)k+1$; this suggests that escape distance,
rather than overall graph size, is the stronger driver, but does not establish it alone.

The reset penalty $\Phi$ does not fix the size of either effect. The corollary predicts the
ball-to-shell ascent ratio at $\mathcal{S}_{\mathrm{int}}$ as $1.91$, $2.15$, $2.40$ and
$2.65$, and the measured geometry effects are $1.71$, $1.45$, $1.70$ and $2.20$. The spur
chain at $L=1$ and the trap chain at $k=32$ share the shell sequence $(1,2,1,2,2)$ at the
ascent vertex, $r=4$, $\Phi=2.625$ and the cell count, yet their schedule effects under ball
geometry are $3.50$ and $1.90$. On the trap chain at $k=32$ the schedule changes the
iteration count by $3.35$ times, from $20$ to $67$, and the calls per iteration by $0.57$,
from $19.2$ to $10.9$. Their product is the call ratio of $1.90$. We did not measure the
same decomposition for the spur at $L=1$.

The shell-continuous column sits at a common setting and not at the cell's own best. The
factorial holds the six schedule constants fixed across both geometries, and $\theta$ was
chosen under ball geometry, so the column shows what the cell does at the setting used
throughout. With its width held at $16$ and $\theta=0.1$, the cell returns the target on all
seven rows at a geometric mean of $51.7$ calls, against $503.1$ for Ball-ArgMin. The
comparison that does not depend on any such choice is the one against the textbook shell
rule, which has no schedule constants to set.

Finally, a randomised family allows an exact test on the per-instance comparison. A
two-sided exact binomial test over twenty paired instances gives $p=1.9\times10^{-6}$ for
Ball-ArgMin against the shell VND, on both the randomised trap chains and the randomised
spur chains ($20/20$ each). The same value holds for $\mathcal{S}_{\mathrm{cont}}$ against
$\mathcal{S}_{\mathrm{int}}$ under ball geometry on the trap chains ($20/20$, with disjoint
ranges of $401$ against $695$). For the shell rule against Ball-ArgMin on the five
non-corridor families of Table~\ref{tab:nonchain}, $p$ lies between $1.9\times10^{-6}$ and
$4.0\times10^{-5}$ ($19$--$20$ of $20$).

\subsection{Control Experiments}
\label{sec:answer}
The random and proximity families of Section~\ref{sec:nonchain} differ from the trap chains
in topology and in the kind of deception planted. They show where the advantage is but not
what produces it. Two controls separate the two, each deleting one feature and keeping the
other.

\subsubsection{Control 1: Deception Removed, Topology Kept}
\label{sec:control1}
Control 1 keeps the trap-chain topology and removes the deception: the gate
descends monotonically and the pocket vertices sit above their entry, so greedy descent
solves it.

\begin{table}[!htbp]\centering
\caption{The trap chain with the deception removed (left), beside the original trap chain
(right). The graph is identical in both and only $f$ differs. The ordering reverses: the
shell rule becomes twice as cheap.}
\label{tab:control}\small
\begin{tabular}{lrrrr}
\toprule
 & \multicolumn{2}{c}{deception removed} & \multicolumn{2}{c}{with deception} \\
Instance & ball & shell & ball & shell \\ \midrule
Chain $k{=}8$   & 74 & \textbf{40} & \textbf{94} & 102 \\
Chain $k{=}32$  & 311 & \textbf{160} & \textbf{384} & 414 \\
Chain $k{=}128$ & 1\,271 & \textbf{640} & \textbf{1\,535} & 1\,662 \\
Chain $k{=}256$ & 2\,551 & \textbf{1\,280} & \textbf{3\,062} & 3\,326 \\ \bottomrule
\end{tabular}
\end{table}

This control rules out ball volume as the sole explanation. On a path, a ball grows
linearly with width ($2w+1$), while on a random near-regular graph it grows much faster
until it covers the graph (Table~\ref{tab:volumes}). If volume alone determined cost,
the ball rule should remain cheaper on the path after deception is removed. Instead,
the shell rule is 1.85--1.99 times cheaper, even though the graph and its ball volumes
are unchanged. Only the objective $f$ differs, so volume alone cannot explain the
observed cost difference.

\subsubsection{Control 2: Corridor Removed, Deception Kept}
\label{sec:control2}
Control 2 keeps the planted deception and removes the corridor, which is what the random
near-regular and proximity graphs of Table~\ref{tab:nonchain} do. On them the shell VND is
cheaper on $19$ to $20$ of the $20$ instances in every family. The two chorded
paths provide a third case: they keep a path-like layout but add long-range chords.
Ball-ArgMin uses 1.49 and 1.66 times as many calls as the shell rule on these paths.

\subsubsection{Both Conditions Are Necessary}
\label{sec:bothnec}
Across the seven families and two controls, Ball-ArgMin's advantage disappears when
either corridor structure or deception is removed. Appendix~\ref{sec:ablation} also
shows that the advantage depends on the continuous schedule $\mathcal{S}_{\mathrm{cont}}$.

The two conditions are not sufficient by themselves. On the three barrier paths, the
search follows a single route and encounters deception, yet Ball-ArgMin uses 98 calls
compared with 78 for textbook shell VND. We do not use the chorded paths to test this
claim: their long-range edges create multiple shortest routes, outside the conditions
considered here. In these instances, a
single widening clears the plateau, so no repeated-ascent penalty from
Corollary~\ref{cor:penalty} applies. Geometry effects of 0.85--0.90 are observed only on
these rows, where the ball is cheaper; Appendix~\ref{sec:ablation} discusses a confound
in this comparison. The results suggest that corridor structure alone is not enough:
escape must also be repeated over a nontrivial distance. Section~\ref{sec:oos} tests this
condition with a second generator.

\subsubsection{Memoised Objective}
\label{sec:memo}
Table~\ref{tab:cache} compares the four rules when repeat inspections are free: each
distinct vertex incurs one call. With this memoised cost, ball and shell geometry have
the same cost to three decimal places on every family. The interior reads counted in
Proposition~\ref{prop:ball} are free when cached. The schedule effect changes from 1.94
to 0.93, reversing which schedule is cheaper. Counting adjacency operations instead
also leaves the geometry effect small (1.022). Thus, the geometry result depends on
the cost of evaluating the objective, not only on graph structure. With independent
measurement noise, each read is a new observation and cannot be cached; as
Proposition~\ref{prop:sampling} shows, repeated ball reads then reduce variance.

\begin{table}[!htbp]\centering
\caption{The two geometric decisions under two cost models. \emph{calls} charges one
objective call per vertex inspected, repeats included, which is the model used
throughout this paper. \emph{cached} charges one call per distinct vertex evaluated,
which is what an implementation that memoises $f$ pays. Each entry is a geometric
mean over the six families on which all four rules solve. The geometry decision
disappears under memoisation.}
\label{tab:cache}\small
\begin{tabular}{lrrr}
\toprule
cost model & geometry & schedule & interaction \\ \midrule
calls, repeats included & 0.963 & \textbf{1.942} & 0.564 \\
cached, distinct vertices & \textbf{1.000} & 0.928 & 0.729 \\ \bottomrule
\end{tabular}
\end{table}

\subsection{Decomposition of Objective Calls}
\label{sec:accounting}
The identities in Section~\ref{sec:ascent} count neighbourhood reads and nothing
else. A full
run also reads the current vertex once per iteration in the stopping test, and its neighbours
once per iteration in the one-hop target test. The evaluator charges all three, so a measured
ratio and a predicted one count different things.

Every objective call falls into one of three places, and Table~\ref{tab:accounting} has a
column for each. A neighbourhood call, written \emph{nbhd}, reads a vertex of the
neighbourhood $V_m$ the rule has just built. These are the calls the identities count. A
\emph{stop} call reads the current vertex $x_m$ in the stopping test at the start of the
iteration. A \emph{hop} call reads one neighbour of the current vertex in the one-hop target
test. The last column, \emph{nbhd share}, is the neighbourhood calls as a fraction of all
the calls the rule makes.

\begin{table}[!htbp]\centering
\caption{What each rule spends its objective calls on. \emph{nbhd} is the quantity
Lemma~\ref{lem:shell} and Proposition~\ref{prop:ball} model, and \emph{stop} and
\emph{hop} are both linear in the number of iterations. The three columns account for
every call except one final confirmation read of the current vertex. It is charged once
per run, and only where the one-hop test did not already report success. Hence
\emph{nbhd}${}+{}$\emph{stop}${}+{}$\emph{hop} equals \emph{calls} or
\emph{calls}${}-1$ on every row.}
\label{tab:accounting}\small
\begin{tabular}{llrrrrr}
\toprule
Instance & rule & calls & nbhd & stop & hop & nbhd share \\ \midrule
Trap chain $k{=}32$ & ball, integer & 731 & 506 & 68 & 156 & 69\% \\
Trap chain $k{=}32$ & Ball-ArgMin & 384 & 303 & 21 & 59 & 79\% \\
Trap chain $k{=}32$ & shell, integer & 719 & 326 & 100 & 292 & 45\% \\
Trap chain $k{=}32$ & shell, continuous & 123 & 70 & 14 & 38 & 57\% \\
Chorded path $N{=}400$ & ball, integer & 151 & 73 & 24 & 54 & 48\% \\
Chorded path $N{=}400$ & Ball-ArgMin & 82 & 68 & 5 & 8 & 83\% \\
Lattice $d{=}3$, $L{=}8$ & ball, integer & 5\,593 & 5\,498 & 20 & 74 & 98\% \\
Lattice $d{=}3$, $L{=}8$ & shell, integer & 621 & 526 & 20 & 74 & 85\% \\ \bottomrule
\end{tabular}
\end{table}

The modelled quantity makes up between $45\%$ and $98\%$ of what a rule spends. The share
rises with the size of one neighbourhood relative to the iteration count, from $45\%$ for the
shell-integer rule on a corridor to $98\%$ for the ball-integer rule on a lattice. This
explains the direction of the error on the trap chain at $k=32$, where
Corollary~\ref{cor:penalty} predicts $1.91$ and $1.02$ is measured. The two rules run $68$ and
$100$ iterations, so the shell rule pays about $1.5$ times the unmodelled per-iteration
overhead. On the modelled calls alone the ratio is $506/326=1.55$, between the two. On the
lattice at $L=8$ one neighbourhood is large and the iteration count is small. The overhead is
negligible there, and the modelled $5\,498/526=10.5$ is close to the measured $9.01$.

The overhead grows with the iteration count, and the schedules differ mainly in that count.
The ball rule runs $68$ iterations under $\mathcal{S}_{\mathrm{int}}$ against $21$ under
$\mathcal{S}_{\mathrm{cont}}$. Of the $347$ calls the schedule saves on that row, $203$ are
neighbourhood calls and $144$ are overhead, so a model that counts only neighbourhood calls
would understate the schedule effect. The \emph{hop} column exceeds \emph{stop} by $1.6$ to
$3.7$ times on every row, because the one-hop test reads every neighbour of the current
vertex. Every method pays this charge, so the shell-integer rule, which runs the most
iterations, spends the smallest share of its calls on neighbourhood reads.

\subsubsection{Adjacency Cost and Locality}
\label{sec:adjacency}
Building $B(x,w)$ or $S(x,w)$ by breadth-first search touches every edge with both endpoints
in the explored region twice and every edge with one endpoint there once. One iteration
therefore costs $\Theta\bigl(\mathrm{vol}_G(B(x,w))\bigr)$ adjacency operations, where
$\mathrm{vol}_G(U)=\sum_{v\in U}\deg(v)$, and $|B(x,w)|$ or $|S(x,w)|+1$ objective reads on
the neighbourhood. These counts depend on the degree distribution and the width, and they
are capped by $|\mathcal{V}|$. On the families of Table~\ref{tab:nonchain} the cap binds at
small width. Table~\ref{tab:volumes} records $|B(x,8)|=400=|\mathcal{V}|$ on the random
near-regular family, where one iteration reads the entire instance. Locality is a property
of the graph and not of the rule.

\section{Limitations}
\label{sec:limits}
\begin{enumerate}
\item \textbf{Size and source of the margin.} On the five corridor rows, textbook shell
VND uses 1.07--1.09 times as many calls as Ball-ArgMin. This advantage comes from the
horizon rule: without it, the geometric-mean ratio is 0.995. Where the shell-continuous
cell solves, Ball-ArgMin uses 1.70 times as many calls on average across the seven rows.
Ball-ArgMin's advantage over that cell is that it solves additional rows where the cell
fails. We did not test textbook shell VND with a wider starting width. We also fixed every
continuous-schedule constant at one value and set the horizon threshold to 0.5. Searching
the constants changes the trap-chain ratio from 1.08 to 1.44 and reverses results on the
barrier paths, chorded paths, and lattices (Appendix~\ref{sec:tuning}). Thus, which graph
families favour the method depends on the chosen constants.

\item \textbf{Scope of the evidence.} The synthetic evaluation uses two generators: the
trap chain and the spur chain. Both have corridor structure, repeated escapes, and pockets
behind gates. The controls that test these conditions change more than one feature, so they
support the conditions jointly rather than isolating each one. Every instance is one we
generated, so the results are not evidence about structure we did not design. The
condition in Eq.~\eqref{eq:iota} can be assessed only after
running both rules, so it explains observed costs but does not predict them.

\item \textbf{Cost model.} We count one objective call per inspection. With memoisation,
neighbourhood geometry does not affect the call count (Table~\ref{tab:cache}). Objective
calls are not wall-clock time, and we do not report timings.

\item \textbf{Noisy evaluation.} The noisy study uses two generators at three sizes. Its
stochastic baselines are confidence-bound racing descent and confidence-based ranking; we
did not tune or report simulated annealing. Under Cauchy noise no rule exceeds $31$ per
cent, so the comparison there separates the rules without any of them being usable.
\end{enumerate}

\section{Conclusion and Future Work}
\label{sec:conclusion}
Neighbourhood shape and width schedule should be considered together. Our results
show that Ball-ArgMin can reduce evaluation cost on corridors with repeated escapes.
It combines geodesic-ball neighbourhoods, multiplicative width growth, a composite
potential, and predictive widening. On the tested synthetic chains, textbook shell
VND uses 1.07--1.09 times as many calls. Removing either the corridor structure or
the deceptive minima removes this advantage. Under noise it reaches the target in
63--73\% of runs against 46--52\% for textbook shell VND at comparable cost, on every
instance and noise level tested. Repeated reads of the ball's interior support this
reliability, and the median comparison under heavy-tailed noise measures that
mechanism directly.

The schedule trade-off changes under noise. The integer schedule is more reliable,
while the multiplicative schedule uses fewer calls per returned target. Future work
should test further escape distances and compare with additional methods designed for
stochastic objectives.

The graph families we tested are limited to corridors we generated. River networks,
rail branches, road and navigation graphs, and field-measured networks remain to be
tested. We also keep the composite potential and widening rule fixed in the main
comparisons; Appendix~\ref{app:ablate} alone examines their contribution relative
to textbook VND.

\appendix
 
\section{Implementations}
\label{app:impl}
All implementations use $\epsilon=10^{-3}$, break ties by choosing
the lower vertex index, and share the same counting evaluator. The four factorial
cells use $\alpha=1$, $\lambda=2$, $\mu=2$, $\theta=0.5$, $w_{\min}=1$, and
$w_{\max}=32$. The continuous cells also use $\sigma_0=2$, $\sigma_{\min}=0.8$,
$\beta=0.85$, growth factor $1.4$, and width map $w=\lceil 2.2\sigma\rceil+2t$.
Textbook shell VND uses $w_{\min}=1$ and $w_{\max}=32$.
 
\paragraph{Provenance of the schedule constants.} We fixed the six constants
$\sigma_0$, $\sigma_{\min}$, $\beta$, the growth factor, the width coefficient $2.2$,
and the horizon rank cap $j_{\max}=7$ before the main experiments. We did not tune
them on the main results. Appendix~\ref{sec:tuning} explores the first five, and
Appendix~\ref{app:sweeps} explores the rank cap; neither search selects or replaces
the settings used in the main experiments. We do not claim these values are optimal
or adopted from another method. Trust-region and pattern-search methods motivate the
multiplicative update pattern \citep{torczon1997pattern,audet2006mads}; the specific
values are ours and are reported for reproducibility. Thus, the results measure one
point in a six-dimensional parameter space, as noted in Section~\ref{sec:limits}.

The width coefficient is underdetermined: any value from 2.01 to 2.50 gives the same
starting width of 5 and minimum width of 2. The width cap is also not tight on the
chain families; every larger cap we tested reduced the cost.

Both neighbourhoods include the current vertex $x$, so the selected vertex $x'$ always
exists and $x\gets x'$ is well defined. The method treats an iteration as stagnant if
$x'=x$ or the horizon rule fires; in either case, it increases the width. If the
clamped width exceeds the distance to every reachable vertex, the shell contains no
new vertices. The method then widens without moving and pays only for the current
vertex's evaluation.
 
The schedule tracks the requested width $w_m$, while the neighbourhood uses the
clamped width $\tilde{w}_m=\min(w_m,w_{\max})$. The clamp does not change the schedule
state: $\sigma$ and $t$ continue to update from $w_m$. Once $w_m$ exceeds the cap, the
neighbourhood stays at $w_{\max}$; the run fails at the next stagnant iteration. This
case occurs only under $\mathcal{S}_{\mathrm{cont}}$, since $\mathcal{S}_{\mathrm{int}}$
reaches $w_{\max}$ exactly.
 
\paragraph{Width cap.} Clamping the width cap, as Algorithm~\ref{alg:all} states, reproduces every count in this paper. Refusing instead turns Ball-ArgMin on the three-dimensional lattice at $L=12$ from $5\,830$ calls into a failure.

\paragraph{Textbook shell VND.} $\mathcal{N}_w=S(x,w)$ without the current vertex; move
to the best strictly $f$-improving vertex if one exists, otherwise widen; reset to
$w_{\min}$ on improvement; no composite potential and no horizon rule; fail at
$w_{\max}$.
 
\paragraph{Tabu Search.} Best non-tabu neighbour, uphill if necessary; recency
list of length $\ell$; aspiration on reaching the target. Long-term memory scores
$v$ as $f(v)+\omega\cdot\mathrm{freq}(v)\cdot\Lambda$ with $\Lambda$ the objective
range over the source's neighbourhood, so $\omega$ is dimensionless and
$\omega=0$ recovers the recency-only baseline. Counters read no objective values.
We report $\omega=1$.
 
\paragraph{Variable neighbourhood search.} Descend, shake to a uniformly random
vertex at distance exactly $w$, descend, accept on strict improvement and reset
$w$, else widen. Sphere enumeration reads adjacency only. Twenty seeds, reported
as the mean.
 
\paragraph{Racing descent} (noisy objective evaluator only). The incumbent and its
neighbours are arms. Each is read once, then reads go to whichever of the two arms
with the lowest lower confidence bounds has been read less often, where the bounds
are $\hat f(a)\mp c\eta/\sqrt{n(a)}$ with $n(a)$ the number of reads of $a$. The
allocation stops when the leading arm's upper bound falls below the second's lower
bound, or after $\text{maxpull}$ reads per arm. The rule then moves to the non-tabu
neighbour of least running mean, uphill if necessary, with a recency list of length
$\ell$. We report $c=1$, $\text{maxpull}=6$ and $\ell=8$.

\paragraph{Confidence ranking} (noisy objective evaluator only), after \citet{halim2026confidence}. The incumbent and its neighbours are the
candidates. Each is read $n_0$ times, then every ordered pair is compared by
$(\hat f(b)-\hat f(a))/\sqrt{s^2(a)/n(a)+s^2(b)/n(b)}>z$, which counts as $a$ ranking
below $b$. Candidates are ranked by significant wins less losses, and a further read
goes to the least-read candidate that no top-ranked candidate significantly beats,
subject to a per-candidate cap of $\lceil \kappa\, s(a)/\eta\rceil$ reads. The
allocation stops when one candidate stands alone or every tied candidate has reached
its cap. The rule then moves to the non-tabu neighbour of least running mean, uphill
if necessary, with a recency list of length $\ell$. We report $n_0=2$, $z=1.64$,
$\kappa=3$ and $\ell=8$, the cheapest of four settings tried at equal reliability.

\paragraph{Omitted refinements.} Reactive list length and candidate-list
strategies for Tabu; pipe, cyclic and mixed orderings for the neighbourhood
sequence \citep{duarte2018vnd}. These are not evaluated here.
 
\section{Proofs of the Ascent Identities}
\label{app:ascent}

\paragraph{Proof of Lemma~\ref{lem:shell}.}
\begin{proof}
The shells $S(x,1),\dots,S(x,r)$ partition $B(x,r)\setminus\{x\}$, since every
vertex within distance $r$ of $x$ lies at exactly one distance from it. Summing
their sizes gives $|B(x,r)| - s_0(x) = |B(x,r)|-1$, and the current vertex is read once
at each of the $r$ widths.
\end{proof}

The shells are disjoint only around a single centre. Successive escape balls on the trap
chain overlap, and the lemma says nothing about that case.

\paragraph{Proof of Proposition~\ref{prop:ball}.}
\begin{proof}
Expand each ball into shells and exchange the order of summation:
\[
\begin{aligned}
\sum_{j=1}^{r}|B(x,j)|
&= \sum_{j=1}^{r}\sum_{i=0}^{j} s_i(x)\\
&= \sum_{i=0}^{r} s_i(x)\,\bigl|\{\,j : 1 \le j \le r,\; j \ge i \,\}\bigr|,
\end{aligned}
\]
and the inner cardinality is $r$ when $i=0$ and $r-i+1$ when $i \ge 1$.
\end{proof}

\paragraph{Proof of Corollary~\ref{cor:penalty}.}
\begin{proof}
$\Phi \ge 1$ because $C_r$ contains the term $|B(x,r)|$ and the rest are positive;
at $r=1$ it is the only term, and for $r \ge 2$ the sum is strictly larger.
For the criterion, $\Phi(x,r+1)-\Phi(x,r) = 1 - C_r\bigl(|B(x,r)|^{-1} -
|B(x,r+1)|^{-1}\bigr) = 1 - C_r\,s_{r+1}/\bigl(|B(x,r)|\,|B(x,r+1)|\bigr)$, whose
sign is that of $|B(x,r)|\,|B(x,r+1)| - s_{r+1}C_r$. Since $|B(x,j)| \le
|B(x,r)|$ for $j \le r$ we have $C_r \le r\,|B(x,r)|$, so
$s_{r+1} \le |B(x,r+1)|/r$ forces $s_{r+1}C_r \le |B(x,r)|\,|B(x,r+1)|$. On the
infinite path $s_{r+1}=2$ and $|B(x,r+1)|=2r+3 \ge 2r$, so the condition holds for
all $r\ge1$. The final ratio is Proposition~\ref{prop:ball} over
Lemma~\ref{lem:shell}.
\end{proof}

\begin{remark}[$\Phi$ is not monotone in general]
\label{rem:nonmono}
Eq.~\eqref{eq:phimono} can fail. Take the broom obtained from a path
$x,v_1,v_2,v_3$ by attaching five pendant vertices to $v_3$, so that
$(s_0,\dots,s_4)=(1,1,1,1,5)$ and $|B(x,\cdot)|=(1,2,3,4,9)$: then
$\Phi(x,3)=9/4=2.25$ while $\Phi(x,4)=18/9=2.0$. A shell that is large next to the ball it
encloses dilutes the re-read penalty, because the vertices read once outnumber those read
repeatedly. The sufficient condition of
Corollary~\ref{cor:penalty} is therefore not necessary, and it fails at some radii on the
lattices and on both non-chain families of Table~\ref{tab:volumes}; the exact
criterion~\eqref{eq:phimono} nevertheless holds at every radius reached on every
graph considered here, so $\Phi$ is increasing throughout
Section~\ref{sec:results}. This is a property of these families and not of the
identity.
\end{remark}

\paragraph{Instantiation on the trap chain.}
Corollary~\ref{cor:penalty} has to be applied at the vertex where an ascent begins, and on
the trap chain that is not the start vertex. Greedy descent enters cell $i$ at $E_i$ and
runs down the pocket to $P^3_i$, and from $P^3_i$ it needs an escape of distance $r=4$ to
$E_{i+1}$. There the shell sizes are $(s_0,\dots,s_4)=(1,2,1,2,2)$ for every interior cell,
since $E_i$ joins both its own gate and the previous cell's. Only the first cell, whose
$E_0$ has degree two, gives $(1,2,1,1,1)$. So $|B(x,4)|=8$, $C_4=3+4+6+8=21$ and
$\Phi=2.63$ on $31$ of the $32$ cells at $k=32$, and $3.00$ on the first. The predicted
ball-to-shell ascent ratio is $C_4/(|B(x,4)|-1+r)=21/11=1.91$. Table~\ref{tab:volumes} is
centred on the start vertex instead, where the same graph gives $|B(x,4)|=11$ and
$\Phi=2.55$. It serves a different purpose, which Section~\ref{sec:accounting} describes.

Against that prediction, Table~\ref{tab:factorial} measures a ball-integer to
shell-integer ratio of $1.02$ at $k=32$. Counting only the modelled reads, the measured
ratio is $506/326=1.55$ against the predicted $1.91$. Per cell, the model predicts $11$
shell reads against $10.2$ measured, and $21$ ball reads against $15.8$ measured. The
ball's shortfall comes from ascents that the horizon rule of Section~\ref{sec:horizon}
ends early.

\section{Instance Generators}
\label{app:gen}
In every family the target carries $f=0$ exactly, assigned after the formulae
below and overriding them, and is the unique vertex at or below
$\epsilon$. All graphs are simple and undirected. Pseudorandom
draws use a single \texttt{mt19937} seeded as stated, and a real in $[0,1)$ means
one raw $32$-bit draw divided by $2^{32}$.
 
\textbf{Spur chain} (Section~\ref{sec:oos}). With $p=L+4$ vertices per cell,
$|\mathcal{V}|=pk+1$; cell $i$ has backbone $b_i=pi$, gate $g_i=pi+1$, spur
$s_{i,j}=pi+1+j$ for $j=1,\dots,L$, and terminal pair $P_i=pi+L+2$,
$Q_i=pi+L+3$, with edges $b_ig_i$, $b_is_{i,1}$, $s_{i,j}s_{i,j+1}$ for
$j<L$, $s_{i,L}P_i$, $s_{i,L}Q_i$ and $P_iQ_i$; $g_i$ joins $b_{i+1}$, or the
target $pk$ when $i=k-1$. The triangle $s_{i,L}P_iQ_i$ is what keeps every vertex
above threshold at degree two or more. Start $b_0$, target $pk$.
\emph{Regular:} $f(b_i)=4(k-i)+3$, $f(s_{i,j})=f(b_i)-0.4j$,
$f(Q_i)=f(b_i)-0.4L-0.4$, $f(P_i)=f(b_i)-0.4L-0.5$ and $f(g_i)=f(b_i)+h$ with
$h=25$. Greedy from $b_i$ descends the spur to $P_i$ and stalls there; the nearest
strictly lower vertex is $b_{i+1}$, at distance $r=L+3$, and the shell sequence at
$P_i$ is $(1,2,1,\dots,1,2,2)$ with $r-3$ interior ones.
\emph{Randomised:} backbone values accumulate backward exactly as the trap chain's
entries do, $f(b_{k-1})=3+3u_1$ and $f(b_i)=f(b_{i+1})+3+3u_2$; within cell $i$,
with $\Delta=f(b_i)-f(b_{i+1})$, the spur descends by successive increments
$(0.10+0.05u)\Delta$ with a fresh $u$ per step, $Q_i$ and $P_i$ sit a further
$0.04\Delta$ and $0.05\Delta$ below the deepest spur vertex, and
$f(g_i)=f(b_i)+10+50u$. Seeds $2234$--$2253$ give the twenty randomised instances.
 
\textbf{Trap chain.} $|\mathcal{V}|=5k+1$; for $i=0,\dots,k-1$ cell $i$ has entry
$E_i=5i$, pocket $P^1_i,P^2_i,P^3_i=5i+1,5i+2,5i+3$ and gate $G_i=5i+4$, with
edges $E_iP^1_i$, $P^1_iP^2_i$, $P^2_iP^3_i$, $P^3_iP^1_i$ and $E_iG_i$, and $G_i$
joined to $E_{i+1}$, or to the target $5k$ when $i=k-1$. The edge $P^3_iP^1_i$
closes the pocket into a triangle, which is what makes $s_1(P^3_i)=2$ and
$s_2(P^3_i)=1$ in Appendix~\ref{app:ascent}. Start $E_0$, target $5k$.
\emph{Regular:} $f(E_i)=4(k-i)+3$ and $f(P^j_i)=f(E_i)-j$, so the pocket descends
away from the target, and $f(G_i)=f(E_i)+h$ with $h=25$.
\emph{Randomised:} entry values accumulate backward from the target,
$f(E_{k-1})=3+3u_1$ and $f(E_i)=f(E_{i+1})+3+3u_2$ with $u_1,u_2$ fresh reals in
$[0,1)$, so successive entries differ by a real gap in $[3,6)$. Within cell $i$,
with $\Delta=f(E_i)-f(E_{i+1})$ (and $\Delta=f(E_{k-1})$ for the last cell),
$f(P^1_i)=f(E_i)-p_1$ with $p_1=(0.15+0.10u_3)\Delta$, and $p_2=p_1+0.15\Delta$,
$p_3=p_2+0.15\Delta$, so the deepest pocket vertex lies $0.45$ to $0.55$ of
$\Delta$ below its entry; $f(G_i)=f(E_i)+10+50u_4$. Draws are consumed in the
order written, cell by cell. The twenty instances use seeds $1234$ to $1253$, and
the selection and held-out halves of Table~\ref{tab:theta} are the first and last
ten of those. \emph{Deception removed} (Table~\ref{tab:control}): same edges,
$f(G_i)=f(E_i)-2$, and $f(P^j_i)=f(E_i)+4+j$, a fixed rise of $5$, $6$ and $7$.
 
\textbf{Chorded path.} Path $0,\dots,N-1$ with $f(i)=N-1-i$ and four chords
joining $a$--$b$, $b$--$c$, $c$--$d$ and $d$--$(N-1)$, where
$(a,b,c,d)=(\lfloor 0.05N\rfloor,\lfloor 0.30N\rfloor,\lfloor 0.65N\rfloor,
\lfloor 0.95N\rfloor)$. The three interior junctions $b$, $c$ and $d$ are raised
by $8$ over the path formula; $a$ is not. Start $0$, target $N-1$;
$N\in\{400,1600\}$.
 
\textbf{Barrier path.} Path $0,\dots,N-1$. For $i\le t$, $f(i)=(t-i)+1$, so greedy
descends into a trap at $t$; for $t<i\le t+w$, $f(i)=h$; beyond that
$f(i)=0.9(N-1-i)/(N-1-t-w)$, which is below $1$ everywhere and so below the trap.
Start $0$, target $N-1$. The three instances use $(N,t,w,h)=(40,15,1,5)$,
$(40,15,2,20)$, $(40,15,4,1000)$: width and height vary together and no claim here
separates them.
 
\textbf{Lattice.} $L^d$ grid with nearest-neighbour edges and no wrap-around,
indexed so that coordinate $0$ varies fastest. $f$ is the $\ell_1$ distance to the
far corner plus two; then the far corner is set to $0$, the start corner to $0.5$
and the vertex two steps from the start along coordinate $0$ to $0.4$. Start the
origin corner, target the far corner. Greedy descent stalls at the start corner
itself, whose neighbours all sit at $\ell_1+2$; the $0.4$ vertex is the nearest
vertex below the start and lies two hops away, so the smallest width that moves
the current vertex is $2$, and beyond it the only vertex anywhere below $0.4$ is the
target. These instances therefore force a rule to grow its neighbourhood until
it reaches the far corner --- $\ell_1$ distance $38$, $19$ and $31$ for
$(d,L)=(2,20)$, $(3,8)$ and $(3,12)$ --- which is why they are the rows that move
with the cap in Table~\ref{tab:cap}, and why the shell VND's $521$ and $1\,737$
calls on graphs of $512$ and $1\,728$ vertices are close to one read per vertex.
 
\textbf{Random near-regular.} \texttt{mt19937}$(\text{seed})$; a Fisher--Yates
shuffle of $0,\dots,N-1$ gives $\pi$; edges $\pi_i\pi_{(i+1)\bmod N}$ form a
Hamiltonian cycle, fixing connectivity and minimum degree two. Then
$\lfloor(\delta-2)N/2\rfloor$ chords are added, each a pair of independent draws
$\texttt{gen()}\bmod N$, rejecting self-loops and duplicates, with at most
$40\times$ that many attempts. Target $\pi_0$; $f(v)=2\,d(v,\text{target})$ by
breadth-first distance; start the last vertex dequeued by that search, which is at
maximum distance. $(N,\delta,n_p)$ are $(400,4,24)$, $(400,6,24)$ and
$(1600,4,96)$.
 
\textbf{Proximity.} \texttt{mt19937}$(\text{seed})$; $N=400$ points drawn in
$[0,1)^{\dim}$, one real per coordinate in coordinate order, $\dim\in\{2,4\}$.
Each point is joined to its $\kappa=8$ nearest others by squared Euclidean
distance, ties to the lower index, and the directed relation is symmetrised by
union. Target the point of smallest norm, ties to the lower index;
$f(v)=10\lVert X_v-X_{\text{target}}\rVert$; start the vertex of largest $f$, ties
to the lower index. $n_p=24$.
 
\textbf{Planting deception.} For $h=0$: candidates are all $v$ other than start
and target with $f(v)>1$, Fisher--Yates shuffled; taking them in order, let
$\ell_v$ be the least $f$ over $v$'s neighbours, skip $v$ if $\ell_v\le0.5$, else
set $f(v)=0.65\ell_v$ and skip if that is $\le0.2$; stop after $n_p$ placements.
For $h>0$: with $d$ the breadth-first distance to the target, junctions are the
$v\neq\text{target}$ with $d(v)>2$ and $\deg(v)\ge3$, Fisher--Yates shuffled;
taking them in order, a junction $j$ not yet used selects the unused neighbour $b$
of least $d$, requiring $d(b)<d(j)$, and needs at least two further unused
neighbours $u\neq b$ with $d(u)\ge d(j)$; then $f(b)=f(j)+h$ and the first two
such $u$ take $0.70f(j)$ and $0.49f(j)$, stopping if either falls to $0.25$ or
below; $j$, $b$ and the two pocket vertices are marked used. No vertices are
added, so $|\mathcal{V}|$ is unchanged.
 
\textbf{Instance selection} (last two families only). Seeds run from $5000$
upward; an instance is kept if no vertex above $\epsilon$ has
degree one, the target is reachable from the start, the target is the unique
vertex at or below $\epsilon$, and greedy descent stalls. The
first twenty kept seeds are the family.
 
\section{Sweeps and Volumes}
\label{app:sweeps}
 
\begin{table}[!htbp]\centering
\caption{The horizon threshold on the randomised trap chains, twenty instances
split into a selection half (seeds $1234$--$1243$) and a held-out half
($1244$--$1253$), at $R_{\max}=32$ throughout. The last column counts rows of
Table~\ref{tab:horizon} --- instances outside this family --- that the setting
fails. A selection rule of the form ``cheapest $\theta$ solving the selection half
entire'' is not identifying here: it never binds and reduces to the largest value
swept. The sweep is reported as a sensitivity study of the operating point, not as
evidence that $\theta=0.5$ is optimal; by the median criterion on this family it is
not.}
\label{tab:theta}\small
\begin{tabular}{lrrrrr}
\toprule
 & \multicolumn{2}{c}{selection half} & \multicolumn{2}{c}{held-out half} & fails \\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
$\theta$ & solved & median & solved & median & elsewhere \\ \midrule
$0$ (disabled) & 10/10 & 410 & 10/10 & 410 & 0 \\
$0.1$ & 10/10 & 403 & 10/10 & 403 & 1 \\
$0.2$ & 10/10 & 405 & 10/10 & 407 & 1 \\
$0.3$ & 10/10 & 409 & 10/10 & 424 & 1 \\
$\mathbf{0.5}$ \emph{(used throughout)} & \textbf{10/10} & \textbf{388} & \textbf{10/10} & \textbf{394} & \textbf{1} \\
$0.8$ & 10/10 & 364 & 10/10 & 365 & 1 \\
$1.0$ & 10/10 & 364 & 10/10 & 348 & 1 \\
$3.0$ & 10/10 & 329 & 10/10 & 329 & 3 \\ \bottomrule
\end{tabular}
\end{table}
 
 The binding constraint lies outside the family and is not detected by the
split: at $\theta=3$ the rule fails both long trap chains, and at every $\theta>0$
it fails the two-dimensional lattice. Two settings, $0.8$ and $1.0$, are cheaper
than the one adopted on both halves at the same failure count, which
Section~\ref{sec:limits} records.
 
\subsection{Effect and Cost of the Horizon Rule}
\label{sec:horizonresult}
 
\begin{table}[!htbp]\centering
\caption{Iterations declared stagnant by the horizon rule, as a fraction of all
iterations, at $\theta=0.5$. The final column is the cost with the rule disabled
($\theta=0$) over the cost with it enabled, so a value above $1$ means the rule
saved calls. The rule is inert under shell geometry on the chorded and barrier
paths and nearly inert under shell geometry on the lattices.}
\label{tab:fires}\footnotesize
\begin{tabular}{lrrrrrr}
\toprule
& \multicolumn{3}{c}{ball $B(x,w)$} & \multicolumn{3}{c}{shell $S(x,w)$} \\
\cmidrule(lr){2-4}\cmidrule(lr){5-7}
Instance & \multicolumn{2}{c}{fire rate} & \multicolumn{2}{c}{} & \multicolumn{2}{c}{} \\
 & $\mathcal{S}_{\mathrm{cont}}$ & $\mathcal{S}_{\mathrm{int}}$ & $\mathcal{S}_{\mathrm{cont}}$ & $\mathcal{S}_{\mathrm{int}}$ & \multicolumn{2}{c}{disabled/enabled} \\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}\cmidrule(lr){6-7}
 & & & & & Ball-ArgMin & shell int. \\ \midrule
Trap chain $k{=}8$               & 20\% & 32\% & 25\% & 26\% & 1.30 & 1.62 \\
Trap chain $k{=}32$              & 25\% & 33\% & 31\% & 31\% & 1.07 & 1.73 \\
Chorded path $N{=}400$           & 50\% & 0\%  & 0\%  & 0\%  & 1.01 & 1.00 \\
Chorded path $N{=}1600$          & 3\%  & 0\%  & 0\%  & 0\%  & 1.11 & 1.00 \\
Barrier path $h{=}5$, $w{=}1$    & 33\% & 10\% & 0\%  & 0\%  & 1.38 & 1.00 \\
Barrier path $h{=}20$, $w{=}2$   & 33\% & 9\%  & 0\%  & 0\%  & 1.38 & 1.00 \\
Barrier path $h{=}1000$, $w{=}4$ & 33\% & 18\% & 0\%  & 0\%  & 1.41 & 1.00 \\
Lattice $d{=}3$, $L{=}8$         & 75\% & 90\% & ---  & 5\%  & 1.37 & 1.04 \\
Lattice $d{=}3$, $L{=}12$        & 83\% & 94\% & ---  & 3\%  & 0.93 & 1.01 \\ \bottomrule
\end{tabular}
\end{table}
 
\begin{table}[!htbp]\centering
\caption{The Ball-ArgMin across the whole $\theta$ sweep, one column per
threshold, $R_{\max}=32$ throughout. $\theta=0$ is the rule disabled. The final
row is the median over the ten held-out randomised chains. Bold marks the setting
used in the rest of the paper.}
\label{tab:horizon}\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{lrrrrrrrr}
\toprule
Instance & $0$ & $0.1$ & $0.2$ & $0.3$ & $\mathbf{0.5}$ & $0.8$ & $1.0$ & $3.0$ \\ \midrule
Trap chain $k{=}8$ & 122 & 122 & 115 & 94 & \textbf{94} & 91 & 91 & 96 \\
Trap chain $k{=}32$ & 410 & 410 & 403 & 384 & \textbf{384} & 381 & 381 & 329 \\
Trap chain $k{=}128$ & 1\,562 & 1\,562 & 1\,555 & 1\,535 & \textbf{1\,535} & 1\,529 & 1\,529 & fails \\
Trap chain $k{=}256$ & 3\,098 & 3\,098 & 3\,091 & 3\,062 & \textbf{3\,062} & 3\,072 & 3\,072 & fails \\
Chorded path $N{=}400$ & 83 & 83 & 83 & 83 & \textbf{82} & 82 & 82 & 95 \\
Chorded path $N{=}1600$ & 323 & 323 & 323 & 323 & \textbf{291} & 291 & 253 & 371 \\
Barrier path $h{=}5$ & 135 & 123 & 123 & 116 & \textbf{98} & 98 & 98 & 93 \\
Barrier path $h{=}20$ & 135 & 123 & 123 & 114 & \textbf{98} & 98 & 98 & 93 \\
Barrier path $h{=}1000$ & 138 & 109 & 109 & 109 & \textbf{98} & 98 & 98 & 93 \\
Lattice $d{=}2$, $L{=}20$ & fails & fails & fails & fails & \textbf{fails} & fails & fails & fails \\
Lattice $d{=}3$, $L{=}8$ & 1\,788 & 1\,307 & 1\,307 & 1\,307 & \textbf{1\,307} & 1\,307 & 1\,307 & 1\,307 \\
Lattice $d{=}3$, $L{=}12$ & 5\,441 & 5\,830 & 5\,830 & 5\,830 & \textbf{5\,830} & 5\,830 & 5\,830 & 5\,830 \\ \midrule
Randomised, held-out median & 410 & 403 & 407 & 424 & \textbf{394} & 365 & 348 & 329 \\ \bottomrule
\end{tabular}
\end{table}
 
At $\theta=0.5$ against the rule disabled, ten of the twelve instances improve,
one gets worse and one fails at every threshold. It saves $1.30$ times on the
shortest trap chain and $1.04$ times in median on the held-out randomised half,
where it is cheaper on all ten instances individually. Against that it costs $7\%$
on the three-dimensional lattice at $L=12$ --- $5\,830$ calls against $5\,441$ with
the rule disabled. The two-dimensional lattice at $L=20$ fails at $R_{\max}=32$
with the rule and without it, and that entry is the one reported as ``fails'' for
the Ball-ArgMin in Table~\ref{tab:main}. The cap decides it and not the rule:
Table~\ref{tab:cap} solves the instance at $R_{\max}=48$, where the rule spends
$1\,627$ calls against $1\,548$ with it disabled, five per cent rather than
feasibility. On a lattice, where the argmin is often nearly tied by symmetry rather
than by deception, the prediction is wrong often. The effect has both signs and no aggregate ordering
is established.
 
\begin{table}[!htbp]\centering
\caption{Ball and shell volumes from the start vertex, with $|\mathcal{V}|$ for
scale. These bound the per-iteration cost of Section~\ref{sec:accounting}. On the
random near-regular family the ball reaches the whole graph at $w=8$, so the ratio
there records saturation rather than the relative expense of the two
neighbourhoods.}
\label{tab:volumes}\small
\begin{tabular}{lrrrrr}
\toprule
Graph & $|\mathcal{V}|$ & $w$ & $|B(x,w)|$ & $|S(x,w)|$ & ratio \\ \midrule
Trap chain $k{=}32$ & 161 & 2 & 6 & 3 & 2.00 \\
Trap chain $k{=}32$ & 161 & 4 & 11 & 3 & 3.67 \\
Trap chain $k{=}32$ & 161 & 8 & 21 & 3 & 7.00 \\
Lattice $d{=}3$, $L{=}8$ & 512 & 4 & 35 & 15 & 2.33 \\
Lattice $d{=}3$, $L{=}8$ & 512 & 8 & 162 & 42 & 3.86 \\
Random $\delta{=}4$, $|\mathcal{V}|{=}400$ & 400 & 4 & 122 & 84 & 1.45 \\
Random $\delta{=}4$, $|\mathcal{V}|{=}400$ & 400 & 6 & 386 & 99 & 3.90 \\
Random $\delta{=}4$, $|\mathcal{V}|{=}400$ & 400 & 8 & 400 & 1 & 400.00 \\
Proximity $8$-NN, $\mathbb{R}^2$ & 400 & 4 & 50 & 18 & 2.78 \\
Proximity $8$-NN, $\mathbb{R}^2$ & 400 & 8 & 159 & 32 & 4.97 \\ \bottomrule
\end{tabular}
\end{table}
 
\begin{table}[!htbp]\centering
\caption{The width cap, swept for Ball-ArgMin at $\theta=0.5$ against the
shell VND at its fixed $w_{\max}=32$. Two rows depend on where the cap is set and
both are lattices, for the reason Appendix~\ref{app:gen} gives: those instances
are solved by growing the neighbourhood until it contains the target.}
\label{tab:cap}\small
\begin{tabular}{lrrrrrrr}
\toprule
Instance & $w_{\max}{=}8$ & $16$ & $24$ & $\mathbf{32}$ & $48$ & $64$ & shell VND \\ \midrule
Trap chain $k{=}32$ & 384 & 384 & 384 & \textbf{384} & 384 & 384 & 414 \\
Randomised $k{=}32$, median & 394\,(12/20) & 388 & 388 & \textbf{388} & 388 & 388 & 414 \\
Chorded path $N{=}400$ & fails & 82 & 82 & \textbf{82} & 82 & 82 & 55 \\
Chorded path $N{=}1600$ & fails & 291 & 291 & \textbf{291} & 291 & 291 & 175 \\
Barrier path $h{=}20$ & fails & 98 & 98 & \textbf{98} & 98 & 98 & 78 \\
Lattice $d{=}2$, $L{=}20$ & fails & fails & fails & \textbf{fails} & 1\,627 & 1\,627 & fails \\
Lattice $d{=}3$, $L{=}8$ & fails & 1\,307 & 1\,307 & \textbf{1\,307} & 1\,307 & 1\,307 & 521 \\
Lattice $d{=}3$, $L{=}12$ & fails & fails & fails & \textbf{5\,830} & 5\,830 & 5\,830 & 1\,737 \\ \bottomrule
\end{tabular}
\end{table}

\begin{table}[!htbp]\centering
\caption{The horizon rank cap $j_{\max}$ of Eq.~\eqref{eq:rho}: objective calls under
ball geometry and the continuous schedule at $\theta=0.5$, every other constant held.
The column $j_{\max}=7$ is the setting used throughout, ``none'' removes the cap so
that $j=|V_m|-1$, and ``cap'' marks a run that reached its width cap without returning
the target.}
\label{tab:jcap}\small
\begin{tabular}{lrrrrrrrr}
\toprule
family & 3 & 4 & 5 & 7 & 10 & 16 & 32 & none \\ \midrule
trap $k=8$           & 122 & 115 & 115 & 94 & 80 & 80 & 80 & 80 \\
trap $k=32$          & 410 & 403 & 403 & 384 & 363 & 368 & 348 & 348 \\
trap $k=128$         & 1\,562 & 1\,555 & 1\,555 & 1\,535 & 1\,546 & 1\,498 & 1\,412 & 1\,412 \\
trap $k=256$         & 3\,098 & 3\,091 & 3\,091 & 3\,062 & 3\,080 & 2\,993 & 2\,842 & 2\,842 \\
spur $k=8$, $L=2$    & 87 & 87 & 87 & 87 & 87 & 87 & 87 & 87 \\
spur $k=32$, $L=2$   & 372 & 372 & 419 & 372 & 389 & 376 & 372 & 372 \\
barrier $N=400$      & 1\,554 & 1\,329 & 1\,297 & 1\,190 & 1\,183 & 1\,019 & 957 & cap \\
lattice $d=3$, $L=8$ & 1\,307 & 1\,307 & 1\,307 & 1\,307 & 1\,307 & 1\,307 & 1\,307 & 1\,307 \\ \bottomrule
\end{tabular}
\end{table}

The cap was fixed with the schedule constants and is not the best of the values
tried. On the trap chains the cost falls as it grows, and over the six chain rows the
geometric mean is $420$ calls at $j_{\max}=7$ against $392$ uncapped, so the setting
used throughout costs seven per cent there. The bound itself is not idle: on the
barrier path the cost runs from $1\,554$ at $j_{\max}=3$ to $957$ at $j_{\max}=32$,
and removing it leaves the run at its width cap without the target. The lattice row
does not move across the range. What the sweep supports is a bound rather than this
bound, and the direction of improvement on the chain families is recorded here rather
than taken.

\begin{table}[!htbp]\centering
\caption{What a firing predicts. Each iteration is scored by whether the next one
fails to descend in $f$. The horizon rule is disabled while the statistic is
recorded, so it never acts on its own prediction. Seventeen instances --- six trap
chains, seven spur chains, three barrier paths and a three-dimensional lattice ---
give $2\,116$ iterations at a base rate of $0.109$.}
\label{tab:jpred}\small
\begin{tabular}{lrrrr}
\toprule
$j_{\max}$ & fires on & iterations & followed by no descent & when it does not fire \\ \midrule
3    & 0.316 & 668   & 0.332 & 0.006 \\
4    & 0.609 & 1\,289 & 0.172 & 0.011 \\
5    & 0.583 & 1\,234 & 0.180 & 0.010 \\
7    & 0.835 & 1\,766 & 0.127 & 0.017 \\
10   & 0.849 & 1\,797 & 0.125 & 0.022 \\
16   & 0.849 & 1\,797 & 0.123 & 0.031 \\
32   & 0.849 & 1\,797 & 0.123 & 0.031 \\
none & 0.849 & 1\,797 & 0.123 & 0.031 \\ \bottomrule
\end{tabular}
\end{table}

The cap moves the rule along the trade of Section~\ref{sec:horizon} rather than
making it uniformly sharper or blunter. A firing is followed by a failure to descend
between three and thirty times more often than a non-firing at every setting
(Table~\ref{tab:jpred}), so the statistic carries information across the whole range; what the cap changes is how
much of the time the rule fires. At $j_{\max}=3$ it is silent on two iterations in
three and sharp when it fires, and at $j_{\max}=7$ and above it fires on five in
six and is correspondingly blunter. The cheaper settings of
Table~\ref{tab:jcap} are the ones that fire more, which is the asymmetry
Section~\ref{sec:horizon} describes: on these families a needless widening is
cheaper than a stall left to run.

\section{Ablation of the Correction Terms}
\label{app:ablate}
This appendix reports what each correction term of Eq.~\eqref{eq:q} contributes. We
rerun the rules with $\mu=0$, with $\alpha=0$, and with both set to zero.
Table~\ref{tab:ablate} reports the ablation for the Ball-ArgMin and Table~\ref{tab:ablate4} repeats it in all four
cells. Neither term drives the schedule effect on the trap chains, where both are
inert in every cell. Off the trap chains the dead-end term is live wherever a
degree-one vertex above threshold exists, and there it engages in the ball-continuous
cell alone, costing between $1$ and $18$ per cent on those rows and moving the
ball-geometry schedule effect from $1.76$--$2.11$ to $1.58$--$1.90$. The recency term
is inert in the ball-continuous cell on every instance reported here but not in every
cell, costing $8$ and $12$ per cent in the ball-integer cell on two barrier paths.
Both terms are inert under shell geometry throughout, because neither a dead end nor a
revisit arises there in these families.
 
\begin{table}[!htbp]\centering
\caption{Correction-term ablation. \emph{Leaves} counts degree-one vertices above
threshold, which is where the dead-end term can act at all.}
\label{tab:ablate}\small
\begin{tabular}{lrrrrr}
\toprule
Instance & full & no dead-end & no recency & neither & leaves \\ \midrule
Trap chain $k{=}32$ & 384 & 384 & 384 & 384 & 0 \\
Trap chain $k{=}128$ & 1\,535 & 1\,535 & 1\,535 & 1\,535 & 0 \\
Chorded path $N{=}400$ & \textbf{82} & 83 & \textbf{82} & 83 & 1 \\
Chorded path $N{=}1600$ & \textbf{291} & 323 & \textbf{291} & 323 & 1 \\
Barrier path $h{=}5$ & \textbf{98} & 116 & \textbf{98} & 123 & 1 \\
Barrier path $h{=}20$ & \textbf{98} & 109 & \textbf{98} & 109 & 1 \\
Lattice $d{=}3$, $L{=}8$ & 1\,307 & 1\,307 & 1\,307 & 1\,307 & 0 \\
Randomised, median & 388 & 388 & 388 & 388 & 0 \\ \bottomrule
\end{tabular}
\end{table}
 
Table~\ref{tab:ablate} shows the dead-end term load-bearing exactly where a dead
end exists --- the chorded and barrier paths each carry one degree-one vertex
above threshold, their start, and removing the term costs between $1$ and $18$ per
cent there. In the continuous-ball cell the recency term is \textbf{inert on every instance in this paper}:
setting $\alpha=0$ reproduces the full method's call count on all eight rows. It
engages only on a landscape that returns the current vertex to a previously occupied
vertex, which none of these families produces. Removing both is not the sum of
removing each --- $123$ against $116$ on the narrowest barrier --- so they
interact through the argmin even where one is individually inert. The leaf count
is for the deterministic families; the randomised chains share the regular chain's
construction and carry no degree-one vertex above threshold either.
The ablation above runs Ball-ArgMin, which is the cell the rest of the
paper reports as ``the ball rule''. Because the factorial comparison rests on the
four cells being matched, the same ablation is also run in each of them.
 
\begin{table}[!htbp]\centering
\caption{Correction terms ablated in all four cells, $\theta=0.5$, $w_{\max}=32$.
Omitted rows carry no information: on both trap chains all four cells are identical
under all four ablations, and under \emph{shell} geometry every cell is unchanged on
every instance, since neither a dead end nor a revisit arises there in these
families. Listed are the two ball cells on the five instances where anything moves.
\emph{sched.} is the schedule effect
$\mathcal{S}_{\mathrm{int}}/\mathcal{S}_{\mathrm{cont}}$ at ball geometry, with the
dead-end term present and absent.}
\label{tab:ablate4}\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{llrrrrrr}
\toprule
& & \multicolumn{4}{c}{objective calls} & \multicolumn{2}{c}{sched., ball} \\
\cmidrule(lr){3-6}\cmidrule(lr){7-8}
Instance & cell & full & no dead-end & no recency & neither & full & no dead-end \\ \midrule
Chorded $N{=}400$  & Ball-ArgMin & 82  & 83  & 82  & 83  & \multirow{2}{*}{1.84} & \multirow{2}{*}{1.82} \\
                   & ball int. & 151 & 151 & 151 & 151 & & \\ \midrule
Chorded $N{=}1600$ & Ball-ArgMin & 291 & 323 & 291 & 323 & \multirow{2}{*}{1.76} & \multirow{2}{*}{\textbf{1.58}} \\
                   & ball int. & 511 & 511 & 511 & 511 & & \\ \midrule
Barrier $h{=}5$    & Ball-ArgMin & 98  & 116 & 98  & 123 & \multirow{2}{*}{1.99} & \multirow{2}{*}{\textbf{1.68}} \\
                   & ball int. & 195 & 195 & \textbf{211} & 211 & & \\ \midrule
Barrier $h{=}20$   & Ball-ArgMin & 98  & 109 & 98  & 109 & \multirow{2}{*}{2.11} & \multirow{2}{*}{\textbf{1.90}} \\
                   & ball int. & 207 & 207 & 207 & 207 & & \\ \midrule
Barrier $h{=}1000$ & Ball-ArgMin & 98  & 109 & 98  & 109 & \multirow{2}{*}{2.09} & \multirow{2}{*}{\textbf{1.88}} \\
                   & ball int. & 205 & 205 & \textbf{229} & 229 & & \\ \bottomrule
\end{tabular}
\end{table}
 
Two points follow from the table. The first bears on the paper's main claim.
 
On the \emph{trap chains} --- the rows carrying the positive result of
Section~\ref{sec:results} --- both terms are inert in all four cells and the
schedule effect is identical to three digits with and without them, so the
principal measured effect is not produced by either correction term.
 
On the \emph{chorded and barrier paths} the dead-end term inflates the
ball-geometry schedule effect, because it engages in the ball-continuous cell and
nowhere else: removing it moves that effect from $1.76$, $1.99$, $2.11$, $2.09$ to
$1.58$, $1.68$, $1.90$, $1.88$ on the four rows where it acts. The quoted range
$1.76$--$2.11$ for the ball-geometry schedule effect is thus partly a property of
the composite potential rather than of the schedule alone on those rows, though
not on the trap chains. The shell-geometry schedule effect is unchanged on every
row, since neither term engages under shell geometry in these families.
 
The \emph{recency term} has no effect in the ball-continuous cell on any family, as the
preceding table shows. It does have one in the ball-integer cell, where removing it costs
$8$ and $12$ per cent on two barrier paths. Its inertness therefore holds only for the
continuous cell.
 
\section{A Search over the Schedule Constants}
\label{sec:tuning}

The constants of the continuous schedule were fixed before the main
experiments and not selected by a parameter search. The horizon
threshold was fixed at $\theta=0.5$, with its sensitivity examined in
Appendix~\ref{app:sweeps}. Here we ask how much the results change when all
six quantities are tuned together. The search is exploratory: the settings are
evaluated on only part of the benchmark and do not replace the
configuration used in the main experiments.

\subsection{Search Space and Best Setting}
\label{sec:searchspace}

We drew 4,000 settings uniformly from
$\sigma_0\in[0.5,6]$,
$\sigma_{\min}\in[0.2,2]$,
$\beta\in[0.5,0.99]$,
growth factor $\in[1.05,3]$,
coefficient $\in[1,4]$, and $\theta\in[0,1]$.
Each setting was scored by the geometric mean of the objective calls
Ball-ArgMin used on the four regular trap chains
($k=8,32,128,256$). No other instances entered the search.
Of the 4,000 settings, 3,574 solved all four chains. Table~\ref{tab:tuned}
reports the best sampled setting. The ten best settings all use a large
starting width, from a large $\sigma_0$ and coefficient, while $\beta$, the
growth factor and $\theta$ vary widely. The starting width therefore appears
to account for much of the improvement.

\begin{table}[!htbp]\centering
\caption{The constants used in the main experiments and the best
setting among the 4,000 sampled values. The starting width is
$\lceil\text{coefficient}\times\sigma_0\rceil$.}
\label{tab:tuned}\small
\begin{tabular}{lrr}
\toprule
 & this paper & searched \\ \midrule
$\sigma_0$            & 2.00 & 5.96 \\
$\sigma_{\min}$       & 0.80 & 1.51 \\
$\beta$               & 0.85 & 0.72 \\
growth factor         & 1.40 & 1.56 \\
coefficient           & 2.20 & 3.78 \\
$\theta$              & 0.50 & 0.14 \\ \midrule
starting width        & 5    & 23 \\ \bottomrule
\end{tabular}
\end{table}

A coordinate refinement found a larger shell-to-ball saving, a geometric
mean of $1.502$ on the four training chains, with $\sigma_0=6.85$,
$\sigma_{\min}=2.11$, $\beta=0.669$, growth factor $1.56$ and coefficient
$4.35$, which gives a starting width of $30$. That is close to the cap
$w_{\max}=32$, so the result depends partly on the cap and does not
establish an interior optimum. The comparisons below use the sampled setting
with starting width $23$, for which the wider benchmark results are
available.

Table~\ref{tab:tunedres} compares this setting with the constants
used in the paper. On the trap chains, the geometric-mean saving
over textbook shell VND rises from $1.083$ to $1.443$. The spur chains,
which were not used for tuning, show the same pattern: the saving rises
from $1.19$--$1.74$ to $1.45$--$1.82$ and keeps increasing with escape
distance.

\begin{table}[!htbp]\centering
\caption{The sampled setting against the constants used in this
paper. Entries are textbook shell VND calls divided by Ball-ArgMin
calls, so larger values indicate greater savings.}
\label{tab:tunedres}\small
\begin{tabular}{lrr}
\toprule
 & this paper & searched \\ \midrule
Trap chain $k{=}8$   & 1.09 & 2.22 \\
Trap chain $k{=}32$  & 1.08 & 1.45 \\
Trap chain $k{=}128$ & 1.08 & 1.27 \\
Trap chain $k{=}256$ & 1.09 & 1.24 \\
Trap chain $k{=}512$ & 1.08 & 1.23 \\
Geometric mean       & 1.083 & 1.443 \\ \midrule
Spur chain $r{=}4$   & 1.19 & 1.45 \\
Spur chain $r{=}5$   & 1.37 & 1.59 \\
Spur chain $r{=}6$   & 1.52 & 1.70 \\
Spur chain $r{=}7$   & 1.74 & 1.82 \\ \bottomrule
\end{tabular}
\end{table}

The tuning also changes the results behind the factorial analysis.
With $\theta=0.14$, the ball-integer variant on the $k=32$ trap chain rises
from $731$ to $1\,627$ calls, and the shell-continuous variant fails on most
tested rows, so the four-cell comparison is no longer available across the
benchmark. The four cells still solve on the chorded path at $N=400$, but one
row cannot replace the broader comparison. Tuned Ball-ArgMin also becomes
cheaper than shell VND where it was dearer before: the three barrier paths fall from
$98$ calls to $65$, $65$, and $71$, against $78$ for shell VND;
the chorded path at $N=400$ falls from $82$ to $40$, against $55$;
and the three-dimensional lattice at $L=8$ falls from $1\,307$
to $518$, against $521$. These reversals show that the boundary between favourable and unfavourable
graph families depends partly on the parameter setting.

The search does not cover the full benchmark. The randomised trap chains
and the random and proximity families of Table~\ref{tab:nonchain} were not
measured under the searched setting, the sensitivity studies of
Appendix~\ref{app:sweeps} were not repeated, and Tabu Search and variable
neighbourhood search were not rerun, so their comparisons keep the original
baseline results. The randomised trap-chain generator in the tuning harness
also did not reproduce every published call count, so its results are not a
complete reproduction of that experiment.

Taken together, the results show that parameter choice accounts for a
substantial part of Ball-ArgMin's measured cost. The searched setting
improves its performance on the corridor benchmarks, but the gains do not
preserve every result of the factorial analysis. The original configuration
therefore remains the basis of the main experiments, and this search shows
how strongly the measured cost depends on the schedule constants.

\section{Component Ablation}
\label{sec:ablation}
To isolate the effects of the two design choices, we compare all four combinations of neighbourhood geometry and width-update schedule, holding the remaining components fixed. Table~\ref{tab:factorial} reports the results. Its first four columns are the four cells in objective calls. The columns that follow divide one cell by another: $g_{\mathcal{S}}$ is the effect of changing the geometry at schedule $\mathcal{S}$, $s_{\mathcal{G}}$ the effect of changing the schedule at geometry $\mathcal{G}$, and the last two columns the two main effects and their interaction.
 
\begin{table}[!htbp]\centering
\caption{Objective-evaluation counts for the four combinations of neighbourhood
geometry (ball or shell) and width-update schedule (integer or continuous). All four
minimise Eq.~\eqref{eq:q}, run the horizon rule at $\theta=0.5$, cap at
$w_{\max}=32$ and read through the same objective evaluator, so they differ only in
geometry and schedule. Bold in the call columns marks the cheapest cell in a row, and
bold in the effect columns the larger of the two effects. $^{\dagger}$The
shell-continuous cell solves $15$ of the $20$ randomised instances and $170$ is the
median over those $15$, not over all twenty, so it is not comparable with the other
three entries in that row and the effect columns for that row are computed from the
integer cells only.}
\label{tab:factorial}\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{lrrrrrrrrrr}
\toprule
& \multicolumn{2}{c}{ball $B(x,w)$} & \multicolumn{2}{c}{shell $S(x,w)$} & \multicolumn{4}{c}{simple effects} & \multicolumn{2}{c}{main / inter.} \\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}\cmidrule(lr){6-9}\cmidrule(lr){10-11}
Instance & cont. & int. & cont. & int. & $g_{\mathrm{int}}$ & $g_{\mathrm{cont}}$ & $s_{\mathrm{ball}}$ & $s_{\mathrm{shell}}$ & geom./sched. & inter. \\ \midrule
Trap chain $k{=}8$    & 94 & 195 & \textbf{36} & 191 & 1.02 & 2.61 & \textbf{2.07} & 5.31 & 1.63 / 3.32 & 0.39 \\
Trap chain $k{=}32$   & 384 & 731 & \textbf{123} & 719 & 1.02 & 3.12 & \textbf{1.90} & 5.85 & 1.78 / 3.34 & 0.33 \\
Trap chain $k{=}128$  & \textbf{1\,535} & 2\,875 & fails & 2\,831 & 1.02 & --- & \textbf{1.87} & --- & --- & --- \\
Trap chain $k{=}256$  & \textbf{3\,062} & 5\,737 & fails & 5\,647 & 1.02 & --- & \textbf{1.87} & --- & --- & --- \\
Randomised $k{=}32$, median & 388 & 748 & \textbf{170}$^{\dagger}$ & 719 & 1.04 & --- & \textbf{1.93} & --- & --- & --- \\
Chorded path $N{=}400$  & 82 & 151 & \textbf{53} & 151 & 1.00 & 1.55 & \textbf{1.84} & 2.85 & 1.24 / 2.29 & 0.65 \\
Chorded path $N{=}1600$ & 291 & 511 & \textbf{233} & 511 & 1.00 & 1.25 & \textbf{1.76} & 2.19 & 1.12 / 1.96 & 0.80 \\
Barrier path $h{=}5$, $w{=}1$    & 98 & 195 & \textbf{78} & 229 & 0.85 & 1.26 & \textbf{1.99} & 2.94 & 1.03 / 2.42 & 0.68 \\
Barrier path $h{=}20$, $w{=}2$   & 98 & 207 & \textbf{78} & 229 & 0.90 & 1.26 & \textbf{2.11} & 2.94 & 1.07 / 2.49 & 0.72 \\
Barrier path $h{=}1000$, $w{=}4$ & 98 & 205 & \textbf{60} & 229 & 0.90 & 1.63 & \textbf{2.09} & 3.82 & 1.21 / 2.83 & 0.55 \\
Lattice $d{=}2$, $L{=}20$ & fails & fails & fails & fails & --- & --- & --- & --- & --- & --- \\
Lattice $d{=}3$, $L{=}8$  & 1\,307 & 5\,593 & fails & \textbf{621} & \textbf{9.01} & --- & 4.28 & --- & --- & --- \\
Lattice $d{=}3$, $L{=}12$ & 5\,830 & 29\,525 & fails & \textbf{1\,909} & \textbf{15.47} & --- & 5.06 & --- & --- & --- \\ \midrule
\multicolumn{5}{l}{geometric mean, the seven complete rows} & 0.95 & 1.70 & 1.96 & 3.50 & \textbf{1.27 / 2.62} & \textbf{0.56} \\ \bottomrule
\end{tabular}
\end{table}
 
\subsection{Simple Effects, Main Effects and the Interaction}
\label{sec:simple}
Table~\ref{tab:factorial} reports both simple effects
($g_{\mathcal{S}}$, geometry at schedule $\mathcal{S}$; $s_{\mathcal{G}}$, schedule
at geometry $\mathcal{G}$), and, on the seven rows where all four cells solve, the
main effects as geometric means of the corresponding pair and the interaction
$s_{\mathrm{ball}}/s_{\mathrm{shell}}$, which equals
$g_{\mathrm{int}}/g_{\mathrm{cont}}$ identically.
 
On these chain- and path-structured rows the schedule effect is the
larger of the two. Its main effect is $2.62$ in geometric mean, range
$1.96$--$3.34$ across rows, against $1.27$ for geometry, range $1.03$--$1.78$. The
simple effects bracket this: varying the schedule alone costs $1.76$ to $2.11$
times under ball geometry and $2.19$ to $5.85$ times under shell geometry, while
varying the geometry alone costs $0.85$ to $1.04$ times at
$\mathcal{S}_{\mathrm{int}}$ and $1.25$ to $3.12$ times at
$\mathcal{S}_{\mathrm{cont}}$. On the three barrier paths at
$\mathcal{S}_{\mathrm{int}}$ the ball is the cheaper geometry, by $10$ to $15$ per
cent.
 
The interaction is substantial and has the same sign on every row. It
is $0.56$ in geometric mean and lies in $[0.33,0.80]$, so the schedule effect is
between a third and four fifths as large under ball geometry as under shell geometry on
every one of the seven rows. At $k=32$ the integer-to-continuous saving is $731$ calls down to
$384$ under the ball and $719$ down to $123$ under the shell. What the continuous
schedule removes is passes rather than the cost of a pass: it starts wide and
advances multiplicatively, so it tries fewer widths, but each width it does try
still costs a whole ball under ball geometry and only a shell under shell geometry.
The geometry therefore caps how much the schedule can save, which is the interaction.
Neither main effect can be quoted without the other, and the small geometric factor
holds only at $\mathcal{S}_{\mathrm{int}}$.
 
On three-dimensional lattices the ordering of the simple effects
reverses. Geometry at $\mathcal{S}_{\mathrm{int}}$ costs $9.0$ and $15.5$ times,
against a schedule effect under ball geometry of $4.3$ and $5.1$. No decomposition
is available on these rows because the shell-continuous cell does not solve, so the
lattices contribute simple effects only and do not appear in
Table~\ref{tab:factorial}. One interpretation consistent with
Proposition~\ref{prop:ball} is that a three-dimensional ball grows as $r^3$, so the
interior a resetting ball re-reads at every width is large relative to the shell
that avoids it, whereas on a corridor the two differ by a constant.
 
The cheapest cell is the least robust. The shell-continuous cell is
cheapest of the four wherever it solves --- seven of twelve instances --- but fails
on the two long trap chains, on all three lattices and on five of the twenty
randomised chains, against one instance and no randomised chain for the continuous
ball, so its lower cost does not transfer across the benchmark.
\subsection{Spread behind the Randomised Median}
\label{sec:spread}
Over the twenty randomised
instances (seeds $1234$--$1253$) the four cells give, as min--max with
interquartile range, $375$--$401$ (IQR $12.5$) and $695$--$797$ (IQR $53$) for the
two ball cells, $89$--$246$ (IQR $80$, over its $15$ solved) for shell-continuous,
and exactly $719$ on all twenty for shell-integer, so randomising the objective
leaves that cell's cost unchanged. The ball ranges are \emph{disjoint} --- the
largest continuous value is below the smallest integer one --- so the schedule
effect on this family is not an artefact of the median.

\subsection{Firing Rate of the Horizon Rule}
\label{sec:firing}
All four cells run Eq.~\eqref{eq:rho} at $\theta=0.5$, so the rule is held fixed
in the sense that matters for parameter-matching. Its \emph{firing rate} is not
fixed, because $\rho_m$ is computed on the current neighbourhood and the two
geometries present different value distributions: a ball contains the current vertex and
the whole interior, hence many near-tied low values, whereas a shell at distance $w$ is
a smaller and more dispersed set. Table~\ref{tab:fires} instruments the firing count.
 On the trap chains the rule fires at $25\%$
against $31\%$ at $k=32$ and $20\%$ against $25\%$ at $k=8$, close but not equal, and
those are the rows carrying the positive result.

\subsection{Residual Confounds}
\label{sec:confounds}
The dead-end term of Eq.~\eqref{eq:q} engages in the
ball-continuous cell alone, which moves the ball-geometry schedule effect from
$1.76$--$2.11$ to $1.58$--$1.90$ on the chorded and barrier paths. The horizon rule
fires at different rates under the two geometries, never under shell geometry on those
rows and between $9$ and $33$ per cent under ball geometry, so part of the geometry
effect there is the widening criterion rather than the neighbourhood shape. A cell
lacking either component would no longer be parameter-matched, so neither confound
can be removed inside this design. On the trap chains both terms are inert in every
cell and the firing rates are close.

\section{Reproduction}
\label{app:repro}
The reproduction package is available at
\url{https://github.com/Maliketh123/Ball-ArgMin} and accompanies this paper as a source
archive. It contains the programs, a build-and-compare script, and the reference
output of every program.
 
Every table in this paper is produced by one
of twenty-six C++20 programs requiring only a compiler: the five-method comparison and the non-chain families, the
four-cell factorial, the call accounting, the threshold sweep in two forms, the
deception-removed control, the volume enumeration and width-cap sweep, the
correction-term ablation in the continuous cell and in all four cells, the horizon
firing counts, the randomised-instance distributions, the per-seed VNS solve counts,
the width-cap audit of Appendix~\ref{app:sweeps}, and --- for the second corridor
generator of Section~\ref{sec:oos} --- the invariant assertions, the five-method
comparison, the factorial and the evaluation of Corollary~\ref{cor:penalty} at its
ascent vertex. Nine further programs cover the noisy objective evaluator: the four
factorial cells under noise, the eight-method comparison of
Table~\ref{tab:noisebase}, the five-instance comparison of Table~\ref{tab:noisegrid},
the repeated-read control, the constant sensitivity of
Table~\ref{tab:noisesens}, the width and threshold sweep of
Table~\ref{tab:noisetuned}, the crossed experiment of Table~\ref{tab:twobytwo}, the
threshold sweep of Table~\ref{tab:thresh}, and the running-median comparison in two
forms, one under the Gaussian evaluator and one across the noise distributions of
Table~\ref{tab:heavy}. Each draws its
noise from a seeded \texttt{mt19937\_64} and one of
\texttt{std::normal\_distribution}, \texttt{std::student\_t\_distribution} or
\texttt{std::cauchy\_distribution}, whose variate sequences are not specified to agree
between standard libraries, so their cells reproduce within sampling error rather
than cell-for-cell. A script builds each, runs it, and
diffs its output against a shipped reference, reporting a pass count. The invariant
assertions run first, since nothing downstream of a violated invariant would be
valid. Graphs are
generated in process; objective counts come from the counting objective evaluator of
Section~\ref{sec:methods}. No timings are reported, so nothing is
hardware-dependent.
 
The package needs only a C++20 compiler. It has no library dependencies and no data
files: every instance is generated in process from the seeds of
Appendix~\ref{app:gen}.

Reproducibility across standard libraries constrains the generators. The trap
chains, chorded paths, barrier paths and lattices are deterministic. The
randomised chains draw from a seeded \texttt{mt19937} by dividing one raw
$32$-bit output by $2^{32}$, which is specified behaviour. The random near-regular
and proximity generators permute candidate vertices with an explicit Fisher--Yates
draw over the generator's raw output rather than with \texttt{std::shuffle}, whose
permutation is not specified to agree between \texttt{libstdc++} and
\texttt{libc++} and which would therefore give different instances on the two
toolchains from the same seed. With that and the seed sequences of Appendix~\ref{app:gen}, every deterministic count
in this paper reproduces cell-for-cell across GCC 13.3.0 / x86-64 and Apple
Clang 17.0.0 / arm64. The suite reports $17$ of $17$ deterministic programs passing on both, which covers
every deterministic table and the invariant assertions on the second
corridor generator of Section~\ref{sec:oos}. The nine programs for the noisy objective
evaluator stand outside that count for the reason given above and have been run on
GCC~13.3.0 / x86-64.
 
\section*{Declarations}

\noindent\textbf{Funding.} No funding was received for conducting this study.

\medskip\noindent\textbf{Competing interests.} The author declares no competing
interests.

\medskip\noindent\textbf{Data availability.} All instances are generated in process by
the accompanying programs from the seeds given in Appendix~\ref{app:gen}, so no separate
data deposit is required.

\medskip\noindent\textbf{Code availability.} The measurement programs described in
Appendix~\ref{app:repro} are available at
\url{https://github.com/Maliketh123/Ball-ArgMin} and accompany this submission as a
source archive.

\medskip\noindent\textbf{Author contributions.} N.A. is the sole author and performed
all stages of the work.

\end{document}